\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={The Generalized Morris Game is EXPTIME-complete},pdfauthor={Yan Ru Pei},pdfkeywords={computational complexity, Nine Men's Morris, Morris games, Generalized Morris Game, EXPTIME-completeness, combinatorial games, two-player games, formula games, alternating Turing machines, planar graphs, token sliding}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\EXPTIME}{\mathsf{EXPTIME}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\APSPACE}{\mathsf{APSPACE}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{co\text{-}NP}}
\newcommand{\Prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\TG}{\mathrm{TG}}
\newcommand{\TGp}{\mathrm{TG}^{+}}
\newcommand{\Board}{\mathrm{Board}^{+}}
\newcommand{\Pin}{\mathrm{Pin}}
\newcommand{\Lz}{\mathcal L}
\newcommand{\rest}{\mathrm{rest}}
\newcommand{\Nw}{\mathsf N}
\newcommand{\Fl}{\mathrm{Fl}}
\newcommand{\Acc}{\mathrm{Acc}}
\newcommand{\enc}{\mathrm{enc}}
\newcommand{\Succ}{\mathrm{succ}}
\newcommand{\inn}{\mathrm{in}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\Nbar}{\overline{N}}
\newcommand{\Eo}{E^{\circ}}
\newcommand{\mv}{\to}
\newcommand{\cD}{\mathcal D}
\newcommand{\cI}{\mathcal I}

\definecolor{redst}{RGB}{165,25,25}
\definecolor{bluest}{RGB}{150,190,240}
\tikzset{
 st/.style={circle,draw=black,line width=0.45pt,minimum size=7.5pt,inner sep=0pt},
 rs/.style={st,fill=redst},
 bs/.style={st,fill=bluest},
 es/.style={st,fill=white},
 rt/.style={rectangle,draw=black,line width=0.45pt,minimum size=7pt,inner sep=0pt,fill=redst},
 bt/.style={rectangle,draw=black,line width=0.45pt,minimum size=7pt,inner sep=0pt,fill=bluest},
 et/.style={rectangle,draw=black,line width=0.45pt,minimum size=7pt,inner sep=0pt,fill=white},
 lab/.style={font=\scriptsize,inner sep=1.2pt},
 hl/.style={line width=6.5pt,yellow!55,line cap=round}
}

\title{The Generalized Morris Game is EXPTIME-complete}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{December 3, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24791785}{DOI 10.5281/zenodo.24791785}}} 

\begin{document}
\maketitle

\begin{abstract}
Leucci and Piccirilli defined the Generalized Morris Game, Nine Men's Morris played from an arbitrary configuration on a graph with a planar straight-line embedding whose mills are the collinear paths of three vertices. They proved that deciding whether a given player can force a win is $\NP$-hard and $\coNP$-hard, observed that it is in $\EXPTIME$, and asked whether it is $\PSPACE$-complete or $\EXPTIME$-complete. In a previous paper we proved it $\PSPACE$-hard. Here we prove that it is $\EXPTIME$-complete. Hardness holds already when no stone is in hand, Blue is to move and the question is whether Red can force a win. The boards are disconnected and use general planar straight-line embeddings: the result does not cover the connected bipartite rectilinear boards of Leucci and Piccirilli's theorem, the variant in which every path of three vertices is a mill, or rules that draw a game after a fixed number of moves without a capture. Three tools turn a Morris board into a token game: a generic drawing in which the designated triples are the only collinear paths, private two-vertex pockets that act as passes, and a pinned target at which Red closes a mill exactly when a Red stone slides into it, after which Leucci and Piccirilli's punisher wins for Red. With them, Red can force a win on the board if and only if Red wins a target game in which tokens slide on a graph, both players may pass, and Red tries to slide a token into an empty target. When the mills are given as a list, this already shows $\EXPTIME$-completeness, for the next player to move, through the token sliding games of Bagan, Deschamps, Galliot, Mikala\v{c}ki and Oijid. For planar boards we build a planar evaluator for a formula game in which each player flips at most one own variable per turn and Red wins when a DNF formula is true at the start of a Red turn; its crossover forces a unique reply to a wave that goes straight and kills a wave that turns. The source is the $\EXPTIME$-completeness of this formula game from a fixed start, which is Chung's Single-formula Flip-Zero-Or-One Lose. We give a self-contained proof from Chandra, Kozen and Stockmeyer's $\APSPACE=\EXPTIME$, with Chung's constructions, because the start position in the printed proof of one step of Chung's chain must be fixed.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

Morris games are played on a board of points joined by segments. Each player first places stones on empty points and then slides them along segments to empty neighbouring points; a player left with three stones may fly a stone to any empty point. Three stones of one player on three consecutive points of a straight line form a \emph{mill}, and a player who closes a mill removes a stone of the opponent. A player with fewer than three stones, or without a legal move, loses \cite[pp.~102--103]{gas96}. Demaine and Hearn listed Nine Men's Morris among the games whose complexities remained unstudied \cite[\S7]{dh09}.

Leucci and Piccirilli \cite{lp26} introduced the \emph{Generalized Morris Game} (GMG), played from an arbitrary configuration on a graph with a planar straight-line embedding, whose mills are the collinear paths of three vertices. They proved that deciding whether the next player to move, or the second player to move, has a winning strategy is $\NP$-hard and $\coNP$-hard, even on connected bipartite graphs with a planar rectilinear embedding and degrees between $2$ and $4$ \cite[Thm.~1, p.~12]{lp26}. The number of configurations is at most exponential in the size of the input, so retrograde analysis places GMG in $\EXPTIME$ \cite[\S4, p.~12]{lp26}, and they asked: ``It would therefore be interesting to narrow this complexity gap, e.g., by showing that GMG is PSPACE-complete or EXPTIME-complete'' \cite[\S4, p.~12]{lp26}. In a previous paper \cite{pei26} we proved that GMG is $\PSPACE$-hard under all the restrictions of their theorem, with exactly one empty vertex. We also observed that on bipartite boards with one empty vertex the play before the first mill is short \cite[Prop.~11.1]{pei26}, so that $\EXPTIME$-hardness has to come from positions with several empty vertices, and we listed what such a reduction must overcome \cite[\S11]{pei26}: free moves that must be harmless, lines that become monochromatic by accident, and the opponent's free choice of the stone to remove. Here we answer the question for GMG with general planar straight-line embeddings.

The decision problems and the rule variants named below are defined in Section~\ref{sec:rules}. \Prob{GMG-Win} asks whether a given player $p^*$ can force a win; reductions are polynomial-time many-one reductions.

\begin{theorem}\label{thm:main}
\Prob{GMG-Win} is $\EXPTIME$-complete. It is $\EXPTIME$-hard already for $p^*=\mathrm{Red}$ on configurations in which no stone is in hand ($b=r=0$) and Blue is to move, on graphs given with a planar straight-line embedding with rational coordinates.
\end{theorem}

The boards of the reduction are disconnected; in general they are not bipartite, and they have vertices of large degree. Theorem~\ref{thm:main} says nothing about connected boards, about the rectilinear class of \cite[Thm.~1]{lp26}, about the variant GMG-NC in which every path of three vertices is a mill, or about the rule N60 that draws a game after $60$ plies without a removal. Membership in $\EXPTIME$ is Leucci and Piccirilli's \cite[\S4, p.~12]{lp26} (Proposition~\ref{prop:member}).

The proof has three layers. The first is a toolkit that turns a Morris board into a token game (Section~\ref{sec:toolkit}). In the \emph{target game} $\TGp$, tokens slide along the edges of a graph, both players may pass, and Red wins by sliding a token into an empty target; Blue never wins, and an infinite play is not a win for Red. The Reduction Lemma (Lemma~\ref{lem:reduction}) builds, for every instance of $\TGp$, a Morris board on which Red can force a win if and only if Red wins $\TGp$; on a planar arena the board is a GMG board. When the lines are given as a list (variant GMG-L), the target games of Bagan, Deschamps, Galliot, Mikala\v{c}ki and Oijid \cite{bdg26} already give:

\begin{theorem}\label{thm:listed}
\Prob{GMG-Win} for the variant GMG-L, in which the mills are given in the input as a list of paths of three vertices, is $\EXPTIME$-complete. Hardness holds already for $p^*$ the next player to move, on instances with $b=r=0$, and on the same instances \Prob{GMG-NotLose} for $p^*$ the second player to move is $\EXPTIME$-hard. The hardness also holds under optional removal, under the rule \emph{protect}, and under the repetition draws R1-full and R3-full. The hardness proof uses the reduction in the proof of \cite[Thm.~22]{bdg26} and the $\EXPTIME$-hardness of eternal domination with a given guard configuration, which Bagan et al.\ cite to Virgile \cite{vir24}.
\end{theorem}

Theorem~\ref{thm:listed} does not cover board-only repetition, N60, GMG-NC or GMG: its arena contains a clique, so its boards are not planar. The Reduction Lemma locates the remaining difficulty of GMG in planarity.

The second layer is a planar evaluator (Sections~\ref{sec:gadgets}--\ref{sec:evaluator}). A $\TGp$ arena $E(\phi)$, built from wires, crossovers, merges and terminals, evaluates a DNF formula $\phi$ in the following \emph{lazy formula game} $\Lz(\phi)$: Blue and Red own disjoint sets of variables, a move flips at most one of the mover's own variables or passes, and Red wins when $\phi$ is true at the start of a Red turn. The Evaluator Lemma (Lemma~\ref{lem:evaluator}) states that Red wins $\TGp$ on $E(\phi)$ from the rest position of an assignment $\alpha$ if and only if Red wins $\Lz(\phi)$ from $\alpha$, with the same player to move. Red evaluates $\phi$ by choosing a term, Blue answers by choosing a literal of it, and a single wave of forced moves carries the choice to the literal's terminal, which reads it. Only one wave ever runs, so a crossover only needs to pass one wave. Ours forces a unique reply to a wave that goes straight and gives Blue a second parry, which kills the wave, when a wave turns (Lemma~\ref{lem:crossover}). Section~\ref{sec:layout} draws $E(\phi)$ in the plane.

The third layer is the source, the lazy formula game from a fixed start:

\begin{theorem}\label{thm:sfl}
For every language $\Pi\in\EXPTIME$ there is a polynomial-time map $w\mapsto(\phi_w,\alpha_w)$ such that $w\in\Pi$ if and only if Red wins $\Lz(\phi_w)$ from $(\alpha_w,\text{Blue to move})$. In every image $\phi_w(\alpha_w)$ is true, and Blue has exactly one move after which $\phi_w$ is false: flipping a particular variable $a$, which leads to $\alpha'_w$ with $\phi_w(\alpha'_w)$ false; so also $w\in\Pi$ if and only if Red wins from $(\alpha'_w,\text{Red to move})$. Hence deciding whether Red wins $\Lz(\phi)$ is $\EXPTIME$-complete on both start conventions, Blue first and Red first with $\phi$ false at the start (membership by retrograde analysis, cf.\ \cite[Lemma~2, p.~19]{chu26}); equivalently, Single-formula Flip-Zero-Or-One Lose with Player~I moving first is $\EXPTIME$-complete. No term of $\phi_w$ repeats a variable, and none is empty.
\end{theorem}

In Chung's terms \cite[Def.~1, pp.~17--19]{chu26}, $\Lz(\phi)$ is Single-formula Flip-Zero-Or-One Lose with Blue as Player~I, who loses as soon as $\phi$ is true after one of his turns, and Red as Player~II; draws count for Player~I. Chung's Theorem~22 states that this game is $\EXPTIME$-complete \cite[Thm.~22, p.~33]{chu26}, through a chain of reductions (Theorems~20--22, pp.~29--34) from linear-bounded alternating Turing machines. Neither the definition nor the decision problem fixes who moves first. In the proof of Theorem~21, the initial values of the variables (p.~31) and the convention that Player~II moves first (p.~33) give a start position from which Player~II wins every reduced instance within four plies, so the start position must be fixed; letting Player~I move first is one way. Since the start matters for our evaluator, we give a self-contained proof of Theorem~\ref{thm:sfl} in Appendix~\ref{app:sfl}, from Chandra, Kozen and Stockmeyer's $\APSPACE=\EXPTIME$ \cite[Cor.~3.6]{cks81}, with Chung's constructions: the latch game, the alternating list with its twist, the guarded checks and the escape gadget.

Theorem~\ref{thm:main} follows from the three layers (Section~\ref{sec:proofmain}): the map $w\mapsto(\phi_w,\alpha_w)$ of Theorem~\ref{thm:sfl}, the evaluator $E(\phi_w)$ at the rest position of $\alpha_w$, and the Morris board of the Reduction Lemma.

\paragraph{Credits.} The rules of GMG, the punisher gadget and the idea that a single mill of one player decides the game, and the membership in $\EXPTIME$ by retrograde analysis are Leucci and Piccirilli's \cite[\S2, \S3.2, \S4]{lp26}. Theorem~\ref{thm:listed} rests on the reduction from eternal domination in the proof of Bagan et al.'s Theorem~22 \cite[p.~20]{bdg26}, and through it on Virgile's theorem \cite{vir24}. The latch game and its simulation of an alternating machine, the alternating list with copy clauses, a twist and choice pairs, the boundary-guarded checks and the escape gadget of Appendix~\ref{app:sfl} are from Chung's thesis \cite[Def.~19, Thms.~16, 20--22]{chu26} (joint work with Brunner, Demaine, Diomidova and Layers, as stated there); the base is Chandra, Kozen and Stockmeyer's \cite{cks81}. The straight-line grid drawing of Section~\ref{sec:layout} is de~Fraysseix, Pach and Pollack's \cite{fpp90}, of which only the standard statement is used. New here are the generic drawings, the pockets, the pinned target and the Reduction Lemma; the target game with Red tokens on targets; the wave wire with door-closers, the interlock, the crossover, the merge, the two terminal reads and the single hub; the evaluator and Blue's strategy against it; and, in Appendix~\ref{app:sfl}, the fixed start, the Red-owned list entries with Red's obligations enforced through the escape gadget, the window formula and the proofs.

\paragraph{Scope.} Theorem~\ref{thm:main} is about GMG with general planar straight-line embeddings and disconnected boards. Whether GMG is $\EXPTIME$-hard under the restrictions of \cite[Thm.~1]{lp26} (connected, bipartite, rectilinear, degrees $2$ to $4$), and whether GMG-NC is $\EXPTIME$-hard, remain open; our generic drawings move vertices off the axes, and under GMG-NC every path of three vertices of the arena is a line.

\paragraph{Organization.} Section~\ref{sec:rules} gives the rules, the decision problems, the target game and the formula game. Section~\ref{sec:toolkit} gives the toolkit, the Reduction Lemma and the proof of Theorem~\ref{thm:listed}. Section~\ref{sec:gadgets} gives the gadgets of the evaluator, Section~\ref{sec:evaluator} the Evaluator Lemma, and Section~\ref{sec:layout} the layout and the proof of Theorem~\ref{thm:main}. Appendix~\ref{app:sfl} proves Theorem~\ref{thm:sfl}. Appendix~\ref{app:checks} lists computer checks; the proofs do not depend on them.

\section{Rules, decision problems and the target games}\label{sec:rules}

\subsection{The Generalized Morris Game}\label{sec:gmg}

We follow \cite[\S2, pp.~3--4]{lp26} and the notation of \cite[\S2]{pei26}. The board is an undirected graph $G=(V,E)$ with a planar straight-line embedding. A configuration is a quintuple $\langle B,R,b,r,p\rangle$: $B,R\subseteq V$ are the disjoint sets of vertices that carry Blue and Red stones, $b$ and $r$ are the numbers of Blue and Red stones still to be placed, and $p\in\{\mathrm{Blue},\mathrm{Red}\}$ is the player to move; the other vertices are \emph{empty}. A move of Blue (Red is symmetric) is: if $b>0$, a \emph{placement} of a stone on an empty vertex; if $b=0$ and $|B|>3$, a \emph{slide} of a Blue stone along an edge to an empty vertex; if $b=0$ and $|B|=3$, a \emph{flight} of a Blue stone to any empty vertex. There is no pass. A mill is a simple path $\langle u,v,w\rangle$ of length two whose three vertices are collinear in the embedding and carry stones of one colour \cite[p.~3]{lp26}. We call a simple path of length two that can be a mill a \emph{line}, so in GMG the lines are the collinear paths of length two; in a straight-line embedding the middle vertex of such a path lies between the other two. A line is \emph{Red} (\emph{Blue}), or a \emph{formed} Red (Blue) mill, when its three vertices carry Red (Blue) stones. A move \emph{closes a mill} if its destination lies, after the move, on a line of the mover's colour. Closing is a property of a move: the destination was empty before it, so the line was not formed before the move; a mill formed in the starting configuration has been closed by no move, and re-forming a mill (sliding a stone out and back) closes it again. If Blue's move closes at least one mill, Blue removes one Red stone; a Red stone that lies on a formed Red mill may be removed only if every Red stone does \cite[p.~3]{lp26}. Then the turn passes. A configuration with $p=\mathrm{Red}$ is won by Blue if $r=0$ and $|R|<3$, or if Red has no legal move \cite[p.~3]{lp26}; symmetrically for Red.

GMG leaves a few points open, and we fix them as follows. Removal is compulsory, and exactly one stone is removed even when a move closes two mills. If a mill is closed while the opponent has no stone on the board, the move stands and nothing is removed (this never arises below). There is no repetition rule: play may be infinite, and an infinite play is a win for neither player. Hands $b,r$ are written in binary.

\begin{definition}\label{def:problems}
\Prob{GMG-Win} \cite[p.~3]{lp26}. Input: a graph $G$ with a planar straight-line embedding (rational coordinates), a configuration $C$ and a player $p^*$. Question: can $p^*$ force a win from $C$, that is, does $p^*$ have a strategy that reaches a configuration won by $p^*$ after finitely many moves against every play of the opponent? \Prob{GMG-NotLose}: the same input; can $p^*$ play so that no configuration won by the opponent is ever reached? It is the complement of \Prob{GMG-Win} for the other player. The \emph{next player to move} is $p^*=p$, the \emph{second player to move} is $p^*\neq p$.
\end{definition}

\paragraph{Mill rules.} Leucci and Piccirilli also consider mills that are any path of three vertices of one colour \cite[\S3.4, p.~10]{lp26}. As in \cite[\S2.2]{pei26}: GMG-NC has the input of GMG and every simple path of length two is a line; GMG-G is an arbitrary graph without an embedding, with every simple path of length two a line; GMG-L is an arbitrary graph together with a list of simple paths of length two, the lines. GMG and GMG-G are special cases of GMG-L. Nothing transfers between GMG and GMG-NC: on the same embedded graph their lines differ.

\paragraph{Rule readings.} Some results below are robust to other readings of the rules, which we name as follows. \emph{Optional removal}: the mover may decline to remove. \emph{protect}: a stone on a formed mill of its own colour is never removable, so a mill closed when all opponent stones are on formed mills removes nothing. \emph{R1-full} (\emph{R3-full}): the game is drawn at the second (third) occurrence of a full configuration $\langle B,R,b,r,p\rangle$; \emph{R1-board} and \emph{R3-board} are the same with the board $(B,R)$ as the key. \emph{N60}: the game is drawn after $60$ plies without a removal.

\begin{proposition}[Leucci--Piccirilli]\label{prop:member}
\Prob{GMG-Win} and \Prob{GMG-NotLose} are in $\EXPTIME$ for GMG-L, and hence for GMG, GMG-NC and GMG-G.
\end{proposition}

\begin{proof}
Leucci and Piccirilli bound the number of configurations of GMG and conclude by retrograde analysis \cite[\S4, p.~12]{lp26}. The same holds for GMG-L: a configuration is $\langle B,R,b,r,p\rangle$, there are at most $2\cdot3^{n}(b+1)(r+1)$ of them for $n=|V|$, which is $2^{\mathrm{poly}}$ in the input size with $b,r$ in binary; moves and mill tests are computed in polynomial time from the list of lines; and ``$p^*$ can force a win'' is reachability of the configurations won by $p^*$ in a finite game graph, decided by the attractor computation in time linear in the size of the graph.
\end{proof}

\subsection{The target games}\label{sec:tg}

\begin{definition}\label{def:tg}
An instance $\TGp(A,T,R_0,B_0,p_0)$ of the \emph{target game} consists of a finite graph $A=(V_A,E_A)$, the \emph{arena}; a set $T\subseteq V_A$ of \emph{targets}; disjoint sets $R_0,B_0\subseteq V_A$ of Red and Blue \emph{tokens}; and the player $p_0$ to move. A position is $(R,B,p)$. A move of $p$ slides one of $p$'s tokens along an edge of $A$ to an empty vertex, or passes. Red wins when a Red move slides a token onto a target that was empty before the move; a Red token standing on a target, at the start or later, is no win. Blue never wins, and an infinite play is not a Red win. $R_0\cap T$ and $B_0\cap T$ may be non-empty. We write $\TG$ for the case $R_0\cap T=\emptyset$.
\end{definition}

$\TGp$ is a reachability game for Red on a finite graph. We use the following standard facts about such games. For $T'\subseteq T$ let $W(T')$ be Red's attractor in the same game with target set $T'$: the least set of positions that contains every Red-to-move position with a slide onto an empty target of $T'$, every Red-to-move position with a move into the set, and every Blue-to-move position all of whose moves lead into the set. Then $W(T')$ is Red's winning region; Red wins from it within a bounded number of moves by the \emph{attractor strategy}, which lowers the attractor rank at every move; every successor of a Red-to-move position outside $W(T')$ is outside; some successor of a Blue-to-move position outside $W(T')$ is outside; and Blue has a positional strategy that stays outside forever.

\emph{Monotonicity:} $T''\subseteq T'$ implies $W(T'')\subseteq W(T')$. Indeed a play consistent with a Red strategy that wins for $T''$ is, in the game for $T'$, the same play up to its first Red slide onto an empty target of $T'$, which is a Red win for $T'$ and comes no later than the slide that wins for $T''$.

\subsection{The lazy formula game}\label{sec:lazy}

Red owns a set $Y$ of Boolean variables and Blue a disjoint set $X$; $\phi$ is a DNF formula over $X\cup Y$, a disjunction of terms, each a conjunction of literals. A position of the \emph{lazy game} $\Lz(\phi)$ is $(\alpha,p)$ with $\alpha$ an assignment and $p$ the player to move. A move of $p$ flips at most one variable of $p$ (a pass is allowed). Red wins when $\phi(\alpha)$ is true at the start of a Red turn; an infinite play is not a Red win.

In Single-formula Flip-Zero-Or-One Lose \cite[Def.~1, pp.~17--19]{chu26}, Player~I owns $X$ and the formula, Player~II owns $Y$, each move flips at most one own variable or passes, Player~I loses as soon as the formula is true after one of his turns, and an infinite play is a draw, counted for Player~I \cite[Thm.~22, p.~33]{chu26}. With Blue as Player~I and Red as Player~II, from any position with Blue to move, and from any position with Red to move and $\phi(\alpha)$ false, ``Red wins $\Lz(\phi)$'' is exactly ``Player~I does not win'', since the test after Player~I's move is the test at the start of Player~II's next turn. The remaining case, Red to move with $\phi(\alpha)$ true, is a Red win in $\Lz(\phi)$ but not an end of Chung's game; it is not needed for hardness (Section~\ref{sec:otherstarts}).

\section{The toolkit and the Reduction Lemma}\label{sec:toolkit}

Throughout this section we work in GMG-L, or in GMG with the lines given by a drawing, and we make the following standing assumption.

\begin{itemize}[nosep]
\item[(S)] No stone is in hand: $b=r=0$ throughout. So every move is a slide, or a flight for a player with exactly three stones on the board.
\end{itemize}

In every play we consider, both players keep more than three stones, so nobody flies; each lemma says where this is used. Boards may be disconnected: GMG asks for a graph with a planar straight-line embedding and says nothing about connectivity.

\subsection{Generic drawings}\label{sec:T1}

\begin{lemma}[generic drawings]\label{lem:T1}
Let $G$ be a graph with a planar straight-line drawing $\Gamma_0$ with rational coordinates, and let $\cD$ be a set of paths of length two of $G$, each collinear in $\Gamma_0$. Assume
\begin{itemize}[nosep]
\item[(P)] every triple $\theta\in\cD$ has a \emph{private} vertex $d(\theta)\in\theta$ that lies on no other triple of $\cD$.
\end{itemize}
Then a planar straight-line drawing $\Gamma$ of $G$ with rational coordinates can be computed in time polynomial in the size of $(G,\Gamma_0)$, such that the collinear paths of length two of $G$ in $\Gamma$ are exactly the triples of $\cD$. Moreover $\Gamma$ moves every vertex by less than any prescribed rational $\eta>0$, and the cyclic order of the edges at every vertex is that of $\Gamma_0$.
\end{lemma}

Condition (P) holds, for instance, when every vertex is the middle of at most one triple of $\cD$ and no middle vertex is an end of a triple of $\cD$: take $d(\theta)$ to be the middle. It also allows a row of four collinear vertices with both of its triples (private vertices: the two outer ones), and two triples crossing at a common middle (private vertices: one end of each). It excludes a row of five with all three of its triples (the middle triple has no private vertex).

\begin{proof}
(1) \emph{Validity facts.} In a planar straight-line drawing, if three vertices $p,q,r$ are collinear with $q$ between $p$ and $r$, an edge $pr$ would pass through $q$, which is not allowed. So a path of length two on three collinear vertices has the geometric middle as its middle vertex, and on a set of collinear vertices every edge joins two vertices that are consecutive on the line; every path of length two inside such a set consists of three consecutive vertices.

(2) \emph{Parametrization.} Call $d(\theta)$ the \emph{dependent} vertex of $\theta$, and every vertex that is no $d(\theta)$ \emph{free}. The other two vertices $x_\theta,y_\theta$ of $\theta$ are free: if $x_\theta=d(\theta')$, then $x_\theta$ lies on $\theta'$ and $\theta$, so $\theta=\theta'$ by (P). In $\Gamma_0$ write $d(\theta)=x_\theta+\kappa_\theta(y_\theta-x_\theta)$ with $\kappa_\theta\in\mathbb Q\setminus\{0,1\}$. The parameters are the coordinates $X$ of the free vertices and the ratios $\kappa=(\kappa_\theta)$; every position is affine in $X$, $d(\theta)$ is bilinear in $(\kappa_\theta,X)$, and each $\kappa_\theta$ moves only $d(\theta)$. Every designated triple is collinear for all parameter values, and while $\kappa_\theta$ stays in the component of $\mathbb R\setminus\{0,1\}$ that contains its value in $\Gamma_0$, the order of the three points on their line is that of $\Gamma_0$. The \emph{support} of a vertex $v$ is $\{v\}$ for $v$ free and $\{x_\theta,y_\theta\}$ for $v=d(\theta)$. Two distinct vertices never have identical position functions (free vertices are independent; a dependent vertex has its own $\kappa$).

(3) \emph{No unwanted collinearity is forced.} Let $\pi=(p,q,r)$ be a path of length two not in $\cD$, and $F_\pi=\det(q-p,r-p)$, a polynomial in $(X,\kappa)$ of degree at most $2$ in each single variable. Suppose $F_\pi\equiv0$; we derive a contradiction.
\begin{itemize}[nosep]
\item[(a)] If a free vertex $v$ of $\pi$ lies in the support of neither of the other two vertices of $\pi$, moving $v$ alone moves one point freely while the other two stay distinct for generic parameters, so $F_\pi\not\equiv0$. Hence every free vertex of $\pi$ is in the support of another vertex of $\pi$.
\item[(b)] If $v=d(\theta)$ lies on $\pi$, then $\partial F_\pi/\partial\kappa_\theta=\det(y_\theta-x_\theta,w_1-w_2)$, where $w_1,w_2$ are the other two vertices of $\pi$. So $F_\pi\equiv0$ forces $\det(y_\theta-x_\theta,w_1-w_2)\equiv0$.
\end{itemize}
\emph{No dependent vertex on $\pi$.} By (a) each of the three free vertices is in the support of another, but the support of a free vertex is itself. Impossible.
\emph{One dependent vertex $d=d(\theta)$.} By (a) both free vertices of $\pi$ lie in $\{x_\theta,y_\theta\}$, so $\pi$ has the vertex set of $\theta$. By (1), $\pi$ and $\theta$ then have the same middle, hence $\pi=\theta\in\cD$. Contradiction.
\emph{Two dependent vertices $d_1=d(\theta_1)$, $d_2=d(\theta_2)$ and one free vertex $f$.} By (a), $f$ is in a support, say $f=x_{\theta_1}$. By (b) for $d_1$, $d_2-x_{\theta_1}$ is parallel to $y_{\theta_1}-x_{\theta_1}$ identically, so $d_2$ stays on the line $x_{\theta_1}y_{\theta_1}$ for all $\kappa_{\theta_2}$, which forces $y_{\theta_2}-x_{\theta_2}\parallel y_{\theta_1}-x_{\theta_1}$ identically, that is $\{x_{\theta_2},y_{\theta_2}\}=\{x_{\theta_1},y_{\theta_1}\}=:\{x,y\}$ (otherwise generic free points break it). In $\Gamma_0$ the four vertices $x,y,d_1,d_2$ are collinear, and $\theta_1,\theta_2$ are two distinct triples of consecutive vertices containing $x$ and $y$, so by (1) the order is $d_1,x,y,d_2$ up to reversal and swapping $x,y$. Then $\pi$, which contains $d_1$ and $d_2$, is not three consecutive vertices, contrary to (1).
\emph{Three dependent vertices.} By (b) for $d_1$, differentiating once more in $\kappa_{\theta_2}$: $\det(y_{\theta_1}-x_{\theta_1},y_{\theta_2}-x_{\theta_2})\equiv0$, so $\theta_1$ and $\theta_2$ have the same free pair; likewise $\theta_3$. But there are at most two distinct triples of consecutive collinear vertices of $\Gamma_0$ that contain the same two vertices $x,y$ (two if $x,y$ are adjacent on the line: the triples just before and just after; otherwise one). Contradiction.

(4) \emph{Computing a good rational point.} Let $\pi_1,\dots,\pi_K$ be the paths of length two of $G$ not in $\cD$ ($K\le\sum_v\deg(v)^2$), and $P_0=(X_0,\kappa_0)$ the parameters of $\Gamma_0$. Each $g_j(\delta):=F_{\pi_j}(P_0+\delta)$ is a nonzero polynomial in at most $15$ variables (three points, each with at most two free vertices and one ratio), of degree at most $2$ in each variable, and can be expanded explicitly. Fix the coordinates of $\delta$ one at a time from $S=\{0,1,\dots,2K\}$: writing $g_j$ as a polynomial in the remaining variables with coefficients in $\mathbb Q[\text{current variable}]$, some coefficient is a nonzero polynomial of degree at most $2$, so at most $2$ values of the current variable make $g_j$ vanish identically after substitution, and among $2K+1$ values one keeps all $g_j$ nonzero. At the end $g_j(\delta)\neq0$ for all $j$. Then $h_j(\varepsilon)=F_{\pi_j}(P_0+\varepsilon\delta)$ is a nonzero univariate polynomial of degree at most $4$ ($h_j(1)\neq0$); its nonzero roots are bounded away from $0$ by Cauchy's bound in terms of its rational coefficients.

The set of planar straight-line drawings of $G$ (distinct points, no vertex on a non-incident edge, non-adjacent edges disjoint, adjacent edges not overlapping) is open, and the designated orders are kept for $\kappa$ near $\kappa_0$. \emph{The margin.} Let $c_0^2$ be the minimum of the exact rationals $|p_u-p_v|^2$ over distinct vertices, $\mathrm{dist}^2(p_v,e)$ over a vertex $v$ and an edge $e$ not incident to $v$, and $\mathrm{dist}^2(e,f)$ over non-adjacent edges (for disjoint segments it is attained at an endpoint, so it is a minimum of four instances of the second kind). Take $c_1=2^{-k}$ with $c_1^2\le c_0^2/16$. For $0<\varepsilon\le1$ every vertex moves by at most $\varepsilon M$, where $M$ is the maximum of $\|\delta_v\|_1$ over free vertices $v$ and, over $\theta\in\cD$, of $\|\delta_{x_\theta}\|_1+|\delta\kappa_\theta|\cdot\|y_\theta-x_\theta\|_1+(|\kappa_\theta^0|+|\delta\kappa_\theta|)(\|\delta_{x_\theta}\|_1+\|\delta_{y_\theta}\|_1)$ (coordinates of $\Gamma_0$). Set
\[
\varepsilon_0=\min\Bigl(1,\ \frac{c_1}{M},\ \frac{\eta}{M},\ \min_\theta\frac{\mathrm{dist}(\kappa_\theta^0,\{0,1\})}{|\delta\kappa_\theta|+1}\Bigr).
\]
For $0\le\varepsilon<\varepsilon_0$ every point of every edge moves by less than $c_1$ (it is a convex combination of the endpoints), so each distance of the three kinds stays at least $c_0/2>0$: vertices stay distinct, no vertex lands on a non-incident edge, non-adjacent edges stay disjoint, and adjacent edges $uv,uw$ cannot overlap, since that needs $w$ on $uv$ or $v$ on $uw$, which the second kind excludes. Planarity holds on all of $[0,\varepsilon_0)$, so the rotation system is constant and each $\kappa_\theta$ stays in its component of $\mathbb R\setminus\{0,1\}$; every quantity is a rational of polynomial bit size. Take $\varepsilon=2^{-m}$, the first power of $2$ below $\varepsilon_0$ and below the absolute value of every nonzero root of every $h_j$. Then $\Gamma=\Gamma(P_0+\varepsilon\delta)$ is planar, has rational coordinates of polynomial size, keeps every triple of $\cD$ collinear, and has $F_{\pi_j}\neq0$ for every $j$: the collinear paths of length two are exactly the triples of $\cD$.
\end{proof}

Lemma~\ref{lem:T1} is a statement about GMG with general planar straight-line drawings. It fails for GMG-NC, where every path of length two is a line whatever the drawing, and it is incompatible with the rectilinear class of \cite[Thm.~1]{lp26}, where every vertex of degree $3$ or $4$ is the middle of a collinear pair of edges and Lemma~\ref{lem:T1} moves vertices off the axes. In GMG-L it is not needed, since the lines are listed. A path of length two lies in one connected component, so components drawn in disjoint regions do not interact: the collinear paths of length two of the union are those of the components.

\subsection{Pockets}\label{sec:T2}

\begin{lemma}[pockets]\label{lem:T2}
Assume (S). Let a player $X$ own a \emph{pocket}: a component $K_X$ of $G$ consisting of one edge, with $X$'s stone on one end and the other end empty. Consider any play from there in which the opponent $Y$ always has more than three stones (so $Y$ never flies, and by (S) never places) and $X$ never flies a stone into or out of $K_X$, up to the first move that removes $X$'s pocket stone. Then at every position of that play:
\begin{enumerate}[label=(\alph*),nosep]
\item $K_X$ holds $X$'s stone and one empty vertex, and never a stone of $Y$;
\item $X$ has a legal move: if $X$ has more than three stones, the slide inside $K_X$; if $X$ has exactly three, a flight (the empty pocket vertex exists);
\item the slide inside $K_X$ closes no mill and leaves every vertex outside $K_X$ as it was: it is a pass;
\item hence $X$ never loses by blockade; $X$ can lose only by having fewer than three stones, that is through removals, which need mills of $Y$.
\end{enumerate}
The pocket stone lies on no line, so $Y$ may remove it with any mill, whatever the removal clause.
\end{lemma}

\begin{proof}
$K_X$ has no edge to the rest of $G$, so a slide into $K_X$ starts in $K_X$; $Y$ does not fly or place, $X$ does not fly into or out of $K_X$, and $K_X$ holds no $Y$ stone at the start, so (a) holds by induction (removals only empty vertices). (b) is immediate from (a). $K_X$ has two vertices, so it contains no path of length two and no line under any mill rule, which gives (c). (d) follows from (b).
\end{proof}

The lemma uses no line structure. In GMG we draw $K_X$ as a short segment far from the rest. With pockets for both players, each player may pass at every turn and neither can be blockaded.

\subsection{The punisher}\label{sec:T3}

The \emph{punisher} $P$ is Leucci and Piccirilli's punisher gadget \cite[\S3.2, ``The punisher gadget'', pp.~6--7, Fig.~6]{lp26}, without their dangling vertex $z$, which they note is not needed for GMG as defined \cite[p.~7, footnote~8]{lp26}, and without their buffer of isolated Red stones; we used it in the same way in \cite[\S8]{pei26}. It has two parts.
\begin{itemize}[nosep]
\item The \emph{flip-flop}: a $2\times4$ grid graph $F_{r,s}$ ($r\in\{0,1\}$, $s\in\{0,\dots,3\}$) with Red stones everywhere except Blue's \emph{lock} on $F_{0,3}$; the Red stone on $F_{1,3}$ is the \emph{shuttle}. The vertices $F_{0,3}$ and $F_{1,3}$ have no neighbours besides $F_{0,2}$, $F_{1,2}$ and each other.
\item The \emph{impasse}: a $2\times4$ grid graph $I_{r,s}$ with Red stones on the row $I_{0,\cdot}$ and Blue stones on the row $I_{1,\cdot}$.
\end{itemize}
The lines of $P$ are the eight row triples $(F_{r,s},F_{r,s+1},F_{r,s+2})$ and $(I_{r,s},I_{r,s+1},I_{r,s+2})$, $s\in\{0,1\}$. In GMG each grid is drawn as a unit rectilinear $2\times4$ grid and forms its own component; its collinear paths of length two are exactly the four row triples, since columns have two vertices and every other path of length two bends. In GMG-L they are listed. Before the lock is removed $P$ is full, so none of its stones can move.

\begin{lemma}[punisher]\label{lem:T3}
Assume (S). Let $X$ be a position right after a Red move that closes a mill, with Red to choose the removal and $P$ in its initial state. Let $N$ be the number of Blue stones outside the row $I_{1,\cdot}$ at $X$, the lock included. Suppose that every line other than the two triples of $I_{1,\cdot}$ contains, at $X$, a Red stone on a vertex other than $F_{1,3}$. Then Red can force a win. Red's strategy moves only the shuttle and wins within $N$ further Red moves; along it Red never flies and keeps the eleven Red stones of the flip-flop and $I_{0,\cdot}$, Blue never flies, and Blue never closes a mill. The conclusion holds whether removal is compulsory or optional, and under protect.
\end{lemma}

\begin{proof}
Red removes the lock: every line through $F_{0,3}$ contains $F_{0,2}$ or $F_{1,3}$, which carry Red, so the lock is on no formed Blue mill and may be removed under either clause. From then on Red moves only the shuttle, $F_{1,3}\mv F_{0,3}$, then $F_{0,3}\mv F_{1,3}$, and so on. Each such move completes a row triple of the flip-flop, which closes a mill, and Red removes a Blue stone outside $I_{1,\cdot}$ while one exists.

By induction over the moves after $X$: Blue never closes a mill, no Red stone is removed, and every line other than the triples of $I_{1,\cdot}$ keeps a Red stone that never moves (Red moves only the shuttle, and the chosen Red stone is not on $F_{1,3}$; the lines through $F_{0,3}$ and $F_{1,3}$ keep $F_{0,2}$ or $F_{1,2}$). A Blue move closes a mill only by completing a line all of whose vertices then carry Blue, so it can only complete a triple of $I_{1,\cdot}$; the stones of $I_{1,\cdot}$ have only each other and $I_{0,\cdot}$ as neighbours and never move, and a mill is closed only by a move onto it. So Blue closes no mill. Every Blue stone outside $I_{1,\cdot}$ is on no Blue line, so Red may remove it (GMG clause, protect, either).

$F_{0,3}$ and $F_{1,3}$ have no neighbours outside the flip-flop, and Blue never flies (it keeps the four stones of $I_{1,\cdot}$), so no Blue stone ever enters them; Red always has the shuttle move and keeps at least eleven stones. After at most $N-1$ shuttle moves, Blue has only the four stones of $I_{1,\cdot}$, is to move, cannot slide and does not fly: Red wins. If Blue is blocked earlier, Red wins earlier. Red's removals are those it wants, so optional removal changes nothing.
\end{proof}

\begin{remark}\label{rem:buffer}
Leucci and Piccirilli's own argument \cite[p.~7]{lp26} adds a buffer of isolated Red stones and counts: under the removal clause of GMG, the buffer absorbs Blue's removals while Red's shuttle removes the Blue stones outside the impasse. That version allows Blue to own Blue lines when Red mills. It does not hold under protect: a Blue stone that shuttles between two Blue lines keeps every Blue stone on a formed Blue mill, so Red can never remove. We do not use it; the boards below satisfy the hypothesis of Lemma~\ref{lem:T3}.
\end{remark}

\subsection{The pinned target}\label{sec:T4}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.2]
\draw[hl] (0,0)--(2,0);
\draw[hl] (1,0)--(1,2);
\draw[line width=0.6pt] (-1.1,0.55)--(0,0)--(-1.1,-0.55);
\draw[line width=0.6pt] (0,0)--(2,0);
\draw[line width=0.6pt] (1,-1)--(1,2);
\node[et,label={[lab,yshift=-1pt]below:$t$}] at (0,0) {};
\node[rs,label={[lab]below right:$a$}] at (1,0) {};
\node[rs,label={[lab]below:$c$}] at (2,0) {};
\node[bs,label={[lab]right:$b$}] at (1,1) {};
\node[bs,label={[lab]right:$b'$}] at (1,2) {};
\node[bs,label={[lab]right:$s$}] at (1,-1) {};
\node[lab,left] at (-1.15,0.55) {arena};
\end{tikzpicture}
\caption{The pin gadget $\Pin(t)$ at a target $t$ (square), intact: Red stones on $a,c$, Blue stones on $b,b',s$. The highlighted lines are the target line $R_t=(t,a,c)$ and the pin line $P_t=(a,b,b')$. Only $a$ is adjacent to the arena.}\label{fig:pin}
\end{figure}

\begin{definition}\label{def:pin}
Let $t$ be a vertex of the arena. The \emph{pin gadget} $\Pin(t)$ adds five vertices $a,c,b,b',s$ and the edges $ta,ac,ab,bb',as$, with the lines $R_t=(t,a,c)$ (the \emph{target line}, middle $a$) and $P_t=(a,b,b')$ (the \emph{pin line}, middle $b$). Its stones are Red on $a$ and $c$, and Blue on $b$, $b'$ and $s$, the \emph{sentinel} (Figure~\ref{fig:pin}). So $a$ has the neighbours $t,c,b,s$; $c$ and $s$ are pendants at $a$, and $b'$ is a pendant at $b$. No other line contains $t$ or a vertex of the gadget. $\Pin(t)$ is \emph{intact} when $a,c$ carry Red and $b,b',s$ carry Blue; \emph{open} when $a$ is empty, $t$ carries Red, and $c,b,b',s$ are as in the intact state; \emph{dead} when $a$ carries Blue, $c$ Red, $b,b'$ Blue and $s$ is empty. Intact and dead say nothing about $t$.
\end{definition}

\begin{lemma}[pinned target]\label{lem:T4}
Assume (S) and that neither player flies. Let $t\in T$; at any time, the start included, $t$ may be empty or carry a Red or a Blue stone.
\begin{enumerate}[label=(\alph*),nosep]
\item \emph{Frozen.} While $\Pin(t)$ is intact, the stones on $c,b,b',s$ cannot move, and the stone on $a$ can move only into $t$, when $t$ is empty. While $\Pin(t)$ is intact and $t$ carries a stone of either colour, no stone of $\Pin(t)$ can move.
\item \emph{Closing.} While $\Pin(t)$ is intact, a move closes $R_t$ if and only if it slides a Red stone from an arena neighbour $u$ of $t$ into the empty $t$, whichever stone it is and whatever $t$ carried before. While a Red stone stands on $t$, $R_t$ is formed and no move closes it; an $R_t$ formed at the start is closed by no move and gives no removal. A Red stone leaving $t$ closes nothing on $R_t$. No move closes $P_t$ while $a$ carries Red.
\item \emph{Escape.} If $\Pin(t)$ is intact, $t$ is empty and Red slides the stone of $a$ into $t$ (an \emph{escape}; $\Pin(t)$ is now open), the move closes no mill. Blue can answer $s\mv a$, which closes $P_t$ and no other mill. The escaped stone is then on no formed Red mill, so it is in Blue's removable set under the GMG clause and under protect, whatever other Red stones stand on formed Red mills. After Blue removes it, $t$ is empty, $\Pin(t)$ is dead, Red has one stone fewer, and every vertex outside $\Pin(t)\cup\{t\}$ is as before the escape.
\item \emph{Dead.} While $\Pin(t)$ is dead and Blue does not move the stone on $a$: the stones on $c,b,b'$ cannot move, no Red stone can enter $\Pin(t)$, $R_t$ is neither Red nor Blue, and no move closes $R_t$ or $P_t$. Stones of either colour may enter and leave $t$ any number of times; a move into $t$ closes no mill.
\item \emph{Blue mills.} Along a play in which at every position every gadget is intact, open or dead, a gadget is open only right after an escape, and Blue moves no stone off a dead $a$, the only Blue moves that close a mill on a gadget line are the pin answers $s\mv a$, at most one per target.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) While $\Pin(t)$ is intact, $a,c,b,b',s$ are occupied; $c$, $s$ and $b'$ have one neighbour each, occupied; $b$ has the occupied neighbours $a,b'$; the only neighbour of $a$ outside $\{c,b,s\}$ is $t$. If $t$ is occupied, $a$ has no empty neighbour.

(b) Let a move close $R_t$. Its destination lies on $R_t$ and was empty, so it is $t$ ($a$ and $c$ are occupied while the gadget is intact); after the move $t,a,c$ carry Red, so the moved stone is Red and did not leave $a$. Without flying it slid from a neighbour of $t$ other than $a$, an arena vertex. Conversely such a slide leaves $t,a,c$ Red with destination $t$, so it closes $R_t$. The rule reads only the destination and the position after the move: the identity of the stone and the history of $t$ do not enter, and a stone that slid out of $t$ and slides back re-forms the mill. While a Red stone stands on $t$, all of $t,a,c$ are occupied, so no move has its destination on $R_t$. A Red stone leaving $t$ lands on an arena vertex, which is not on $R_t$ (it may close $R_u$ if it lands on an empty target $u$ whose gadget is intact: (b) for $u$). $P_t$ is Blue only with Blue on $a$.

(c) After $a\mv t$ the vertex $a$ is empty and $t$ lies on $R_t$ only: nothing closes. The move $s\mv a$ puts Blue on $a$ with $b,b'$ Blue, so $P_t$ closes; the other line of $a$, $R_t$, carries Red on $t$ and $c$, so it is not Blue: one mill, one removal. The escaped stone lies on $R_t$ only, which now has Blue on $a$, so it is on no formed Red mill; the set of Red stones on no formed Red mill is then non-empty and contains it, so the alternative ``every stone in a mill'' is not in force, and the stone is removable under the GMG clause and under protect. After its removal $t$ is empty, $a$ Blue, $s$ empty, and $c,b,b'$ unchanged: dead. Only $t$, $a$ and $s$ changed.

(d) The only neighbour $a$ of $c$, the neighbours $a,b'$ of $b$, and the neighbour $b$ of $b'$ are occupied. The only gadget vertex adjacent to the arena is $a$, which carries Blue, and $s$ is adjacent only to $a$: no Red stone can enter $\Pin(t)$. $R_t$ is not Red, since $a$ is Blue. It is not Blue either: $c$ can be entered only from $a$, whose stone does not move, so $c$ never carries Blue. A move closes $P_t$ only by landing on $a$, $b$ or $b'$, which stay occupied. A move into $t$ has its destination on $R_t$ only, which is neither Red nor Blue afterwards.

(e) A Blue move that closes a gadget line closes $R_{t'}$ or $P_{t'}$ for some $t'$. $R_{t'}$ would need Blue on $c_{t'}$, which is Red while $\Pin(t')$ is intact or open and never Blue while it is dead, by (d). $P_{t'}$ is closed only by a move landing on $a_{t'}$ ($b,b'$ are occupied in all three states), so $a_{t'}$ is empty and $\Pin(t')$ is open: $t'$ carries the escaped Red stone and $c_{t'}$ Red, so the Blue stone comes from $s$ or from $b$, and from $b$ it leaves $b$ empty and closes nothing. So the move is the pin answer $s\mv a$, after which $\Pin(t')$ is dead (by the hypothesis, Blue's removal did not take $c_{t'}$). An escape needs Red on $a_{t'}$, which a dead gadget never has again: its Blue stone on $a$ does not move and no Red stone can enter $\Pin(t')$, by (d). So there is at most one pin answer per target.
\end{proof}

The target $t$ is an \emph{end} of its target line. Only $a$ touches $t$, so there is at most one escape per target, and the target line can never become Blue. (With $t$ in the middle of a line $(a,t,c)$ whose two ends are pinned, both ends can escape and be pinned, after which a Blue token entering $t$ closes $(a,t,c)$ as a Blue mill and removes a Red stone that the argument does not control.)

\subsection{The board and the Reduction Lemma}\label{sec:reduction}

\begin{definition}\label{def:board}
For an instance $\TGp(A,T,R_0,B_0,p_0)$, the board $\Board(A,T,R_0,B_0,p_0)$ of GMG-L consists of
\begin{itemize}[nosep]
\item the arena $A$;
\item at every $t\in T$ the pin gadget $\Pin(t)$, with its stones;
\item a Red and a Blue pocket (Lemma~\ref{lem:T2}): two components, each one edge with its owner's stone on one end;
\item the punisher $P$ of Section~\ref{sec:T3}, as two components;
\item the lines $R_t$, $P_t$ ($t\in T$) and the eight row triples of $P$, and no others;
\item Red stones on $R_0$ and Blue stones on $B_0$; $b=r=0$; $p_0$ to move.
\end{itemize}
\end{definition}

For $t\in R_0\cap T$ the line $R_t$ is a formed Red mill at the start, as are the full Red rows of $P$ and the Blue rows of $I_{1,\cdot}$. Neighbours: $a\sim t,c,b,s$; $c\sim a$; $s\sim a$; $b\sim a,b'$; $b'\sim b$; $ta$ is the only edge between a gadget and the arena, and no line other than $R_t$ contains $t$. Red starts with $|R_0|+2|T|+12$ stones (eleven in $P$ and one in its pocket), Blue with $|B_0|+3|T|+6$ (the lock, the four of $I_{1,\cdot}$ and one in its pocket). The \emph{arena position} of a board position is (Red stones on $V_A$, Blue stones on $V_A$, player to move).

\begin{lemma}[moves on the board]\label{lem:M}
Assume (S), that both players have more than three stones, that $P$ is in its initial state, that both pocket stones are in their pockets, that every gadget is intact or dead, and that no Blue stone has left a dead $a$. Then Red's legal moves are the slides of Red arena stones along arena edges, the Red pocket slide, and the escapes $a\mv t$ at intact gadgets with $t$ empty; Blue's legal moves are the slides of Blue arena stones along arena edges, the Blue pocket slide, and the moves of the Blue stone on a dead $a$ (to $s$, or to $t$ when $t$ is empty), which Blue's strategies below never use.
\end{lemma}

\begin{proof}
Nobody flies (more than three stones, $b=r=0$), so every move is a slide. $P$ has no empty vertex and no edge to the rest. Each pocket is a component with one stone and one empty vertex (Lemma~\ref{lem:T2}(a)). Gadgets: Lemma~\ref{lem:T4}(a) and~(d); in a dead gadget the empty $s$ is adjacent only to $a$. The only neighbours of an arena vertex outside $A$ are the vertices $a$ of gadgets, which are occupied in both states.
\end{proof}

\begin{lemma}[Reduction Lemma]\label{lem:reduction}
Red can force a win in \Prob{GMG-Win} (GMG-L) on the board $\Board(A,T,R_0,B_0,p_0)$ if and only if Red wins the target game $\TGp(A,T,R_0,B_0,p_0)$. If $A$ is given with a planar straight-line drawing with rational coordinates, $\Board(A,T,R_0,B_0,p_0)$ has a planar straight-line drawing with rational coordinates, computable in polynomial time, whose collinear paths of length two are exactly its lines; so the same equivalence holds for GMG.
\end{lemma}

\begin{proof}
($\Leftarrow$) \emph{Red wins $\TGp$ $\Rightarrow$ Red wins on the board.} Let $\sigma$ be a winning strategy of Red in $\TGp$. Red plays $\sigma$ on the board (a slide of $\TGp$ as that slide, a pass as the Red pocket slide) and never escapes. Claim, at every position before $\sigma$'s winning slide: (J1) no move has closed a mill and no stone has been removed; (J2) every gadget is intact, $P$ is in its initial state, and both pocket stones are in their pockets; (J3) the arena position is a position of a $\TGp$ play consistent with $\sigma$. Induction: (J1), (J2) and the stone counts make Lemma~\ref{lem:M} apply, with no dead gadget.
\begin{itemize}[nosep]
\item \emph{Red's move.} $\sigma$'s move is a pass or a slide that is not a win, so a slide lands on a non-target arena vertex, which lies on no line: it closes nothing, also when it leaves a target $t$ and breaks a formed $R_t$ (Lemma~\ref{lem:T4}(b)). The pocket slide closes nothing (Lemma~\ref{lem:T2}(c)).
\item \emph{Blue's move.} By Lemma~\ref{lem:M}, Blue's legal moves are arena slides and the pocket slide, that is, the Blue moves of $\TGp$. An arena slide lands on a non-target (no line) or on a target $t'$, whose only line $R_{t'}$ has Red on $c_{t'}$: it closes nothing. Blue loses no stone and always has a move (Lemma~\ref{lem:T2}(b)), so the play goes on as a $\TGp$ play consistent with $\sigma$.
\end{itemize}
Since $\sigma$ wins, after finitely many plies it prescribes a slide of a Red arena stone from $u$ onto an empty target $t$. $\Pin(t)$ is intact, so the move closes $R_t$ (Lemma~\ref{lem:T4}(b)), whether this stone or another one stood on $t$ at the start or earlier. By (J1) it is the first closing move of the play; let $X$ be the position after it, Red to choose the removal. At $X$, $P$ is in its initial state and every line other than the triples of $I_{1,\cdot}$ carries a Red stone on a vertex other than $F_{1,3}$: $R_{t'}$ and $P_{t'}$ carry $a_{t'}$ (intact), the flip-flop rows carry $F_{0,1}$ or $F_{1,1}$, and the rows of $I_{0,\cdot}$ are Red. This is the hypothesis of Lemma~\ref{lem:T3}, and (S) holds, so Red can force a win: Red removes the lock (on no Blue line), then shuttles and removes the Blue stones outside $I_{1,\cdot}$. The further formed Red mills ($R_{t''}$ for $t''$ carrying a Red stone at $X$) play no role, since Lemma~\ref{lem:T3} asks only for a Red stone on each line and Red's removals take Blue stones. Flying: before $X$ nobody lost a stone (Red has at least $12$ stones, Blue at least $6$); from $X$ on, Lemma~\ref{lem:T3} keeps Red's eleven stones of $P$ and Blue's four of $I_{1,\cdot}$.

($\Rightarrow$) \emph{Red does not win $\TGp$ $\Rightarrow$ Red cannot force a win on the board.} Let $T_{\mathrm{live}}$ be the set of targets whose gadget is intact. Blue keeps the following at every Red turn:
\begin{itemize}[nosep]
\item[(I1)] no Red move has closed a mill (the Red mills formed at the start, on $R_t$ for $t\in R_0\cap T$ and in $P$, are allowed);
\item[(I2)] every gadget is intact or dead, and every dead $a$ carries the Blue stone of a pin answer, not moved since;
\item[(I3)] the arena position (Red to move) is outside $W(T_{\mathrm{live}})$;
\item[(I4)] $P$ is in its initial state, both pocket stones are in their pockets, Blue has lost no stone, and Red has lost exactly one stone per dead gadget (the escaped one).
\end{itemize}
Start: $T_{\mathrm{live}}=T$. If $p_0=\mathrm{Red}$, (I3) holds because Red does not win $\TGp$. If $p_0=\mathrm{Blue}$, $(R_0,B_0,\mathrm{Blue})$ is outside $W(T)$; Blue makes a $\TGp$ move (an arena slide, or the pocket slide as a pass) to a position outside $W(T)$, and an arena slide closes nothing (as in ($\Leftarrow$)). By (I4), Red has at least $|R_0|+|T|+12$ stones and Blue at least $6$, so Lemma~\ref{lem:M} applies at every Red turn. By (I3) no Red arena stone is then adjacent to an empty live target. Red does one of the following.
\begin{itemize}[nosep]
\item \emph{A slide of a Red arena stone, or the pocket slide.} In $\TGp$ with targets $T_{\mathrm{live}}$ this is a Red move from a position outside $W(T_{\mathrm{live}})$, so it is no slide into an empty live target (that would win at once), and the new position, Blue to move, is outside $W(T_{\mathrm{live}})$. Its destination is a non-target (on no line) or a dead target, where $R_t$ has Blue on $a$ (Lemma~\ref{lem:T4}(d)); the pocket slide is a pass (Lemma~\ref{lem:T2}(c)): nothing closes. Blue answers by a $\TGp$ move that keeps the arena position outside $W(T_{\mathrm{live}})$: the pocket slide, or an arena slide, which closes nothing (its destination is a non-target or a target $t'$ whose $R_{t'}$ is never Blue, Lemma~\ref{lem:T4}(b), (d)). (I1)--(I4) hold at the next Red turn.
\item \emph{An escape at an intact $\Pin(t)$, $t$ empty.} Blue answers $s\mv a$, closing $P_t$, and removes the escaped stone (Lemma~\ref{lem:T4}(c)). The arena is as before the escape and Red is to move; $\Pin(t)$ is dead and $T_{\mathrm{live}}$ loses $t$. By monotonicity $W(T_{\mathrm{live}}\setminus\{t\})\subseteq W(T_{\mathrm{live}})$, so (I3) holds, and so do (I1), (I2), (I4). The escape and the answer act as a pass of each player. Whatever $t$ carried before (say a token of $R_0\cap T$ that has left) and carries later, $\Pin(t)$ stays dead (Lemma~\ref{lem:T4}(d); Blue never moves its stone on $a$), so $T_{\mathrm{live}}$ only shrinks.
\end{itemize}
Lemma~\ref{lem:M} leaves no other Red move, so the invariant holds along every play. By (I1) Red removes nothing, so Blue keeps at least $6$ stones and always has its pocket move (Lemma~\ref{lem:T2}(b)): neither win condition of Red (Blue with fewer than three stones, or without a legal move, at Blue's turn) ever holds, and an infinite play is no win.

\emph{The drawing.} Lemma~\ref{lem:T1} is a statement about a graph and a set of lines. Draw $A$ as given; attach each $\Pin(t)$ in a small disc around a ray at $t$ that is not the direction of an arena edge (Lemma~\ref{lem:discs} gives an explicit choice of rational coordinates of polynomial size); apply Lemma~\ref{lem:T1} to the component(s) containing the arena with the designated triples $R_t,P_t$, whose private vertices $c$ of $R_t$ and $b'$ of $P_t$ satisfy~(P); and draw the pockets and the two grids of $P$ as separate components far away. The collinear paths of length two are then exactly $R_t$, $P_t$ and the row triples of $P$, and GMG on this drawing is GMG-L on $\Board(A,T,R_0,B_0,p_0)$.
\end{proof}

\paragraph{Formed Red mills and the removal clause.} The only removals in these plays are Red's in Lemma~\ref{lem:T3} (Blue stones) and Blue's after pin answers. After a pin answer at $t$, the formed Red mills are $R_{t'}$ for each live $t'$ carrying a Red stone, and the full Red rows of $P$. Blue's removable set under the GMG clause is every Red stone on none of them: the escaped stone, the Red pocket stone, Red arena stones on non-targets and on dead targets, $a_{t'}$ and $c_{t'}$ of each live $t'$ not carrying Red ($P_{t'}$ has Blue $b$), and $c$ of each dead gadget. It always contains the pocket stone, so the alternative ``every Red stone in a mill'' never applies: formed mills never enlarge Blue's choices, they only remove options Blue's strategy does not use, and the escaped stone is always available. Protect gives the same set; under optional removal Blue chooses to remove.

\begin{remark}[other readings]\label{rem:readings}
The Reduction Lemma also holds under optional removal, under protect, and under R1-full and R3-full. The removals are those described above, wanted by their makers and legal under each removal reading. In ($\Leftarrow$) Red may take $\sigma$ to be the attractor strategy of $\TGp$, which lowers the attractor rank at every ply, so no arena position and hence no board configuration repeats before $X$; after $X$ every Red move removes a Blue stone; so a full-configuration draw never fires along Red's winning plays. In ($\Rightarrow$) a draw rule creates no Red win. It does not cover R1-board, R3-board or N60, and flying, stones in hand, the Lasker option and the case of a mill closed against an empty board never arise.
\end{remark}

\subsection{Lines given as a list: proof of Theorem~\ref{thm:listed}}\label{sec:listed}

Bagan, Deschamps, Galliot, Mikala\v{c}ki and Oijid study Maker--Breaker games in which each player has a fixed number of tokens on a hypergraph; with \emph{token sliding}, a token may move from $u$ to $v$ only if some hyperedge contains both \cite[p.~19]{bdg26}, a move puts a token on an unoccupied vertex \cite[p.~2]{bdg26}, pass moves are allowed \cite[p.~2]{bdg26}, Maker wins by filling a hyperedge with her tokens, and Breaker wins if he prevents this forever or if the game reaches the same state twice \cite[p.~2]{bdg26}; Maker plays first \cite[Prop.~3, p.~4]{bdg26}. Their Theorem~22 states: ``Deciding the winner of a token positional game with token sliding is EXPTIME-complete, even restricted to hypergraphs of rank 2 and Maker having a single token'' \cite[Thm.~22, \S5.3, p.~20]{bdg26}.

Its proof reduces from eternal domination \cite[p.~19]{bdg26}: on a graph $G$ with a set $D$ of guards, each turn Attacker attacks a vertex $v\notin D$, and Defender must move one guard from a neighbour of $v$ onto $v$; Attacker wins when Defender cannot, and otherwise play lasts forever and Defender wins. Bagan et al.\ cite its $\EXPTIME$-completeness with a given guard configuration to Virgile \cite{vir24}. From $(G,D)$ with $V(G)=\{v_1,\dots,v_n\}$ the proof builds the position $P(G,D)=(H,M,B)$ with $V(H)=\{u_i\}\cup\{u'_i\}$, hyperedges $E_1=\{\{u'_i\}\}$, $E_2=\{\{u_i,u'_i\}\}$, $E_3=\{\{u_i,u_j\}:i\neq j\}$, $E_4=\{\{u'_i,u'_j\}:v_iv_j\in E(G)\}$, Maker's token set $M=\{u_{i_0}\}$ for some $i_0$ with $v_{i_0}\in D$, and Breaker's $B=\{u'_i:v_i\in D\}$, and proves that Attacker wins the eternal domination game on $(G,D)$ if and only if Maker wins the $(1,|D|)$-game with token sliding from $P(G,D)$ \cite[p.~20]{bdg26}.

The statement of Theorem~22 gives hardness for the class of all rank-$2$ token sliding positions with one Maker token, which includes positions with tokens still in hand; our boards cannot model those, since placement is compulsory in GMG. We need hardness for the family $\{P(G,D)\}$, in which every token is on the board. The statement does not give that; its proof does, through the map $(G,D)\mapsto P(G,D)$, the equivalence of \cite[p.~20]{bdg26}, and Virgile's theorem. This is Bagan et al.'s own reduction, used as printed. The printed proof needs some $v_{i_0}\in D$; for $D=\emptyset$ and $V(G)\neq\emptyset$ Attacker wins at once, so eternal domination restricted to $D\neq\emptyset$ stays $\EXPTIME$-hard.

\begin{lemma}\label{lem:B}
For a token sliding position with all tokens on the board, Maker wins Bagan et al.'s game (with the rule that a repeated state is a Breaker win) if and only if Red wins $\TG$ on the sliding graph, with the singleton hyperedges as targets, Maker's tokens as Red tokens, Breaker's as Blue tokens, and Red to move.
\end{lemma}

\begin{proof}
A state is (Maker's set, Breaker's set, player to move) \cite[proof of Lemma~20, p.~19]{bdg26}. With one Maker token only a singleton hyperedge can be filled, and filling it is moving the token onto the empty vertex. If Maker has a winning strategy under the repetition rule, every play consistent with it reaches a Maker win before any state repeats; a $\TG$ play consistent with the same strategy agrees with such a play up to that point, so Red wins $\TG$. Conversely, if Red wins $\TG$, the attractor strategy lowers the attractor rank at every ply, so no state repeats and the play reaches a Maker win: Maker wins under the repetition rule. (Bagan et al.\ make the same remark for reachability games in the proof of their Theorem~21, p.~19.)
\end{proof}

Bagan et al.'s remark that Maker ``cannot win through the hyperedges of size 2'' \cite[p.~20]{bdg26} is the reason the singleton hyperedges are the only targets. We rely on the equivalence of \cite[p.~20]{bdg26} as stated, and checked it. \emph{Attacker wins $\Rightarrow$ Maker wins:} Maker moves to $u_i$ for each attack on $v_i$ (clique $E_3$; $u_i$ is empty since Breaker's tokens are on the $u'$); this threatens $u'_i$ (edge $E_2$); the only vertices adjacent to $u'_i$ are $u_i$ (Maker's) and the $u'_k$ with $v_kv_i\in E(G)$, so Breaker must slide a guard token along $E_4$, which is a legal Defender move; every Maker move is a threat, so Breaker never has a free move and his tokens stay on the $u'$ of the current guard set. \emph{Defender wins $\Rightarrow$ Breaker wins:} Breaker keeps his tokens on the $u'$ of the guards and Maker's token on some $u_j$ with $u'_j$ guarded; Maker's token can only move inside the clique or pass; Breaker passes when the new $u'_j$ is guarded and otherwise copies Defender's answer.

\begin{proof}[Proof of Theorem~\ref{thm:listed}]
Membership is Proposition~\ref{prop:member}. Hardness: given $(G,D)$ with $D\neq\emptyset$, compute $P(G,D)$, and then $\Board(A,T,\{u_{i_0}\},B,\mathrm{Red})$ with $A$ the sliding graph of $H$, that is $(V(H),E_2\cup E_3\cup E_4)$, and $T=\{u'_i\}$; it has $2n$ arena vertices, $5n$ gadget vertices, $4$ pocket vertices, $16$ punisher vertices and $2n+8$ lines, and $\{u_{i_0}\}\cap T=\emptyset$. The following are equivalent:
\begin{enumerate}[label=(\roman*),nosep]
\item Attacker wins eternal domination on $(G,D)$;
\item Maker wins the $(1,|D|)$-game with token sliding from $P(G,D)$ (by \cite[p.~20]{bdg26});
\item Red wins $\TG(A,T,\{u_{i_0}\},B,\mathrm{Red})$ (by Lemma~\ref{lem:B});
\item Red, to move, can force a win on the GMG-L board (by Lemma~\ref{lem:reduction}).
\end{enumerate}
Eternal domination with given guards is $\EXPTIME$-complete \cite{vir24}, as cited in \cite[p.~19]{bdg26}. $\EXPTIME$ is closed under complement, so \Prob{GMG-NotLose} for Blue, the second player, is $\EXPTIME$-hard on the same boards.

\emph{Robustness.} The only removals are Red's in Lemma~\ref{lem:T3} (stones on no Blue mill) and Blue's pin answers (the escaped stone, on no Red mill), wanted by their makers, so optional removal and protect change nothing. In ($\Leftarrow$) of Lemma~\ref{lem:reduction} Red may take $\sigma$ to be the attractor strategy of $\TG$, along which the attractor rank drops at every ply, so no $\TG$ state repeats; until Red's mill every gadget is intact, so no board configuration repeats either; in the punisher phase every Red move removes a Blue stone. So a full-configuration draw never fires along Red's winning plays, and in ($\Rightarrow$) a draw rule cannot create a Red win: R1-full and R3-full give the same answers. Board-only repetition is not claimed (a board can recur with the other player to move), and N60 is not covered. Flying, stones in hand, the Lasker option and the case of a mill closed against an empty board never arise.
\end{proof}

Theorem~\ref{thm:listed} is not a statement about GMG: the arena contains a clique on $n$ vertices and a copy of an arbitrary graph, so the board is not planar. Nor is it about GMG-NC or GMG-G, where every path of length two of the clique would be a line. The Reduction Lemma shows what is missing for GMG: an $\EXPTIME$-hardness proof for $\TGp$ on planar arenas transfers to \Prob{GMG-Win} with no further Morris work. Sections~\ref{sec:gadgets}--\ref{sec:layout} give one.

\section{The gadgets of the evaluator}\label{sec:gadgets}

From now on we work in $\TGp$; Lemma~\ref{lem:reduction} turns the arena into a Morris board at the end (Section~\ref{sec:proofmain}). All vertices in Sections~\ref{sec:gadgets} and~\ref{sec:evaluator} are arena vertices, and a \emph{target} is a vertex of $T$; on the board it carries a pin gadget. Throughout, $\phi=T_1\vee\dots\vee T_m$ is a DNF over Red's variables $r_1,r_2,\dots$ and Blue's variables $b_1,b_2,\dots$ in which no term repeats a variable and no term is empty; Theorem~\ref{thm:sfl} produces such formulas (general DNFs are discussed in Remark~\ref{rem:normal}).

\paragraph{Vocabulary.}
\begin{itemize}[nosep]
\item A \emph{threat} is a position with Blue to move in which Red, if it were Red's move, could slide into an empty target. A Blue move \emph{parries} if after it Red has no slide into an empty target.
\item A Red move is a \emph{wave step} if it slides a token off a target $v$ onto an adjacent empty vertex (it \emph{opens} $v$). The token can slide back, so a wave step always makes a threat. A wave step is \emph{forcing with reply $\beta$} if $\beta$ is the only Blue move that parries.
\item A Blue token on a target $\tau$ is \emph{pinned} if a Red token is adjacent to $\tau$: if it moves, Red slides into $\tau$.
\item A set $S$ of vertices is \emph{frozen} in a position if no token standing on $S$ has a legal move.
\item A wave is \emph{dead} if no Red token on a target has an empty neighbour other than a pocket vertex and no empty target has a Red neighbour. Then Red has no wave step and no winning slide.
\end{itemize}

\paragraph{Parts.}
\begin{itemize}[nosep]
\item A \emph{Red stone on a target}, written $\rho$ on $v$: the moving part of a wave.
\item A \emph{home} $h$: a vertex (a target only at a Red-literal terminal, below) with a Blue \emph{guard} on it, and a Blue \emph{door-closer} on a pendant vertex $h.d$.
\item An \emph{interlock}: a Blue stone on a target $\tau$ adjacent to exactly two wire targets.
\item \emph{Variable pockets}: for each variable an edge with one token; Red's variable $r$ has the pocket $\{m^0,m^1\}$, Blue's variable $b$ the pocket $\{q^0,q^1\}$; the token on the vertex with superscript $1$ means ``true''. These are arena vertices, not the pockets of Lemma~\ref{lem:T2}.
\item The \emph{hub} $f$: one empty vertex.
\end{itemize}
The \emph{rest position} has every vertex of every part occupied as described, except $f$ and one vertex of each variable pocket.

\subsection{Wires}\label{sec:wires}

A \emph{wire} is a path $h_0 - v_1 - h_1 - v_2 - \dots - v_n - h_n$ with $\rho_i$ on the target $v_i$ and $h_i$ a home. The $v_i$ have no other neighbours except interlock targets where stated; the $h_i$ have none except their door pendants. We write $g_i$ for the guard of $h_i$.

\begin{lemma}[wire step]\label{lem:wire}
Suppose the wire is at rest except that $h_{i-1}$ is empty, and Red is to move.
\begin{enumerate}[label=(\alph*),nosep]
\item $\rho_i:v_i\mv h_{i-1}$ is a wave step, forcing with reply $g_i:h_i\mv v_i$. Afterwards $h_i$ is empty, $g_i$ is pinned on $v_i$ ($\rho_i$ is adjacent), and $\rho_i$ has no legal move.
\item If instead Red makes a move that does not put a token on $h_{i-1}$ and makes no other threat, Blue can play the door-closer $h_{i-1}.d\mv h_{i-1}$; afterwards the wire is frozen.
\item At rest the wire is frozen.
\end{enumerate}
\end{lemma}

\begin{proof}
(c) Every vertex of the wire and every neighbour of one is occupied. (a) The only empty target with a Red neighbour is $v_i$. Its neighbours are $h_{i-1}$ (now $\rho_i$) and $h_i$ ($g_i$); $g_i$ is the only Blue token that can enter $v_i$, and no other Blue move stops $\rho_i$ from sliding back. After the reply, the neighbours $v_{i-1}$, $v_i$ and the pendant of $\rho_i$ are occupied ($v_{i-1}$ by the earlier reply or by its stone). (b) After the door-closer's move every vertex of the wire and every neighbour of one is occupied.
\end{proof}

So a wave moves along a wire with one Red step and one forced Blue reply per vertex pair, in either direction: the wire is symmetric, and with $h_i$ empty instead, $\rho_i$ steps to $h_i$ and $g_{i-1}$ must block.

\subsection{The crossover and the merge}\label{sec:crossover}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.25]
\foreach \p/\q in {-2/0, 2/0, 0/2, 0/-2} {\draw[line width=0.6pt] (0,0)--(\p,\q);}
\draw[line width=0.6pt] (-1,0)--(-1,1)--(0,1)--(1,1)--(1,0)--(1,-1)--(0,-1)--(-1,-1)--cycle;
\draw[line width=0.6pt] (-2,0)--(-2.6,0) (2,0)--(2.6,0) (0,2)--(0,2.6) (0,-2)--(0,-2.6);
\draw[line width=0.6pt] (0,0)--(0.4,-0.4);
\draw[line width=0.6pt] (-2,0)--(-2,0.55) (2,0)--(2,0.55) (0,2)--(-0.55,2) (0,-2)--(-0.55,-2);
\node[bs,label={[lab]above right:$c$}] at (0,0) {};
\node[bs,label={[lab]right:$c.d$}] at (0.4,-0.4) {};
\node[rt,label={[lab]below left:$v_W$}] at (-1,0) {};
\node[rt,label={[lab]above right:$v_E$}] at (1,0) {};
\node[rt,label={[lab]above left:$v_N$}] at (0,1) {};
\node[rt,label={[lab]below left:$v_S$}] at (0,-1) {};
\node[bt,label={[lab]above left:$\tau_{NW}$}] at (-1,1) {};
\node[bt,label={[lab]above right:$\tau_{NE}$}] at (1,1) {};
\node[bt,label={[lab]below left:$\tau_{SW}$}] at (-1,-1) {};
\node[bt,label={[lab]below right:$\tau_{SE}$}] at (1,-1) {};
\node[bs,label={[lab]below:$h_W$}] at (-2,0) {};
\node[bs,label={[lab]below:$h_E$}] at (2,0) {};
\node[bs,label={[lab]right:$h_N$}] at (0,2) {};
\node[bs,label={[lab]right:$h_S$}] at (0,-2) {};
\node[bs] at (-2,0.55) {}; \node[bs] at (2,0.55) {}; \node[bs] at (-0.55,2) {}; \node[bs] at (-0.55,-2) {};
\end{tikzpicture}
\caption{The crossover $X$ at rest, with its four outer homes. Squares are targets, circles other vertices; dark red marks Red stones and light blue Blue stones. Each home carries a guard and has a door pendant with a door-closer. Wire $a$ runs $h_W,v_W,c,v_E,h_E$ and wire $b$ runs $h_S,v_S,c,v_N,h_N$; the interlock target $\tau_{XY}$ is adjacent to $v_X$ and $v_Y$ only.}\label{fig:crossover}
\end{figure}

\paragraph{The crossover $X$.} Its vertices are a home $c$, with the guard $g_c$ and a door-closer on the pendant $c.d$; four targets $v_W,v_E,v_S,v_N$ adjacent to $c$, with Red stones $\rho_W,\rho_E,\rho_S,\rho_N$; and four interlocks $\sigma_{NW}$, $\sigma_{NE}$, $\sigma_{SW}$, $\sigma_{SE}$ on targets $\tau_{NW}$, $\tau_{NE}$, $\tau_{SW}$, $\tau_{SE}$, where $\tau_{XY}$ is adjacent to $v_X$ and $v_Y$ and to nothing else. Each $v_X$ has one more neighbour, its \emph{outer home} $h_X$, a home of the wire that continues there. Wire $a$ is $\dots h_W - v_W - c - v_E - h_E\dots$ and wire $b$ is $\dots h_S - v_S - c - v_N - h_N\dots$ (Figure~\ref{fig:crossover}). It is planar: $c$ in the middle, the arms in the cyclic order $W,N,E,S$, each interlock in the face between its two arms.

\begin{lemma}[crossover]\label{lem:crossover}
Let $X$ and its four outer homes be at rest.
\begin{enumerate}[label=(\alph*),nosep]
\item \emph{Frozen.} No token on $X$ or on an outer home has a legal move. Each interlock is pinned twice.
\item \emph{Straight.} Let $h_W$ become empty (its guard was pulled west), Red to move. Then $\rho_W:v_W\mv h_W$ is forcing with reply $g_c:c\mv v_W$; then $\rho_E:v_E\mv c$ is forcing with reply $g_E:h_E\mv v_E$. Afterwards $h_E$ is empty and the wave continues east; every token on $X$ is pinned or has no legal move; all four interlocks are still pinned.
\item \emph{Turn.} After $\rho_W:v_W\mv h_W$, $g_c:c\mv v_W$, the step $\rho_N:v_N\mv c$ is parried by $g_N:h_N\mv v_N$ and also by $\sigma_{NW}:\tau_{NW}\mv v_N$. After the second parry the wave is dead: no Red token of $X$ or of the west wire has a legal move, no home is empty, and the empty target $\tau_{NW}$ has only Blue neighbours, both pinned. The same holds for $\rho_S$ with $\sigma_{SW}$.
\item \emph{Pause.} After $\rho_W:v_W\mv h_W$, $g_c:c\mv v_W$, if Red does not move a token onto $c$, Blue plays $c.d\mv c$ and $X$ is frozen.
\item \emph{One shot.} After (b), a later wave arriving at $h_S$ or $h_N$ is parried by a free interlock and dies.
\end{enumerate}
By the symmetry of $X$ the same holds for the other three arrival directions.
\end{lemma}

\begin{proof}
(a) All vertices of $X$, the outer homes and the pendants are occupied, and they are the only neighbours. $\tau_{XY}$ has the Red neighbours $\rho_X$ and $\rho_Y$.

(b) After $\rho_W:v_W\mv h_W$ the empty target $v_W$ has the Blue neighbours $g_c$ (on $c$), $\sigma_{NW}$ and $\sigma_{SW}$. $\sigma_{NW}$ is pinned by $\rho_N$ (on $v_N$, adjacent to $\tau_{NW}$), and $\sigma_{SW}$ by $\rho_S$. So $g_c:c\mv v_W$ is the only parry. After $\rho_E:v_E\mv c$ the empty target $v_E$ has the Blue neighbours $g_E$, $\sigma_{NE}$ (pinned by $\rho_N$) and $\sigma_{SE}$ (pinned by $\rho_S$): the only parry is $g_E:h_E\mv v_E$. Now $\rho_W$ sits on $h_W$ next to $v_W$, and $\rho_E$ on $c$ next to $v_W$ and $v_E$, so $g_c$ and $g_E$ are pinned; $\rho_N$ and $\rho_S$ have no empty neighbour; $\sigma_{NW},\sigma_{NE}$ are pinned by $\rho_N$ and $\sigma_{SW},\sigma_{SE}$ by $\rho_S$.

(c) After $\rho_N:v_N\mv c$ the empty target $v_N$ has the Blue neighbours $g_N$, $\sigma_{NW}$ and $\sigma_{NE}$. $\sigma_{NE}$ is pinned by $\rho_E$ (at home). $\tau_{NW}$ has the neighbours $v_W$ (now $g_c$, Blue) and $v_N$ (empty): no Red neighbour, so $\sigma_{NW}$ is free and $\sigma_{NW}:\tau_{NW}\mv v_N$ parries. Afterwards: $\rho_N$ on $c$ has the neighbours $v_W$ ($g_c$), $v_N$ ($\sigma_{NW}$), $v_E$ ($\rho_E$), $v_S$ ($\rho_S$) and $c.d$ (door-closer): no move. $\rho_W$ on $h_W$ has the neighbours $v_W$ ($g_c$), its west neighbour (occupied by the reply of the previous step) and the pendant: no move. $\rho_E$ has the neighbours $c$, $h_E$, $\tau_{NE}$ and $\tau_{SE}$, and $\rho_S$ the neighbours $c$, $h_S$, $\tau_{SW}$ and $\tau_{SE}$, all occupied. The neighbours $v_W,v_N$ of $\tau_{NW}$ hold Blue tokens, pinned by $\rho_W$ and $\rho_N$. No home is empty.

(d) After $c.d\mv c$ all vertices are occupied.

(e) After (b), let $\rho_S$ open $v_S$ (into $h_S$, emptied by a wave from the south). The Blue neighbours of $v_S$ are $\sigma_{SW}$, $\sigma_{SE}$ and the token on $c$, which is now Red ($\rho_E$). $\tau_{SW}$ has the neighbours $v_W$ ($g_c$) and $v_S$ (empty); $\tau_{SE}$ has $v_E$ ($g_E$) and $v_S$: both interlocks are free and either one parries, vacating no home.
\end{proof}

So a wave that goes straight makes two wave steps in $X$, each forcing with a unique reply: Blue never has a spare move. A wave that turns makes a wave step that is not forcing: Blue has a second parry, the interlock between the two arms used, and that parry vacates nothing, so the wave is dead. An unused $X$ is frozen.

\paragraph{The merge $M$.} A home $c$ (guard, door-closer) adjacent to three Red stones on targets: two \emph{inputs} $v_1,v_2$ and one \emph{output} $v_E$; and one interlock $\sigma$ on a target $\tau$ adjacent to $v_1$ and $v_2$. The other neighbours of the inputs are the last homes of two wires, and the other neighbour of the output is the next home. In the \emph{chained form}, used by the layout of Section~\ref{sec:layout}, the output may instead be an input of the next merge $M'$: it is adjacent to the centre $c'$ of $M'$ and to its interlock target $\tau'$, with no home in between; while $M'$ is at rest, the stone on $\tau'$ is pinned by the other input of $M'$.

\begin{lemma}[merge]\label{lem:merge}
Let $M$ and its outer homes be at rest.
\begin{enumerate}[label=(\alph*),nosep]
\item $M$ is frozen.
\item If input wire $1$ delivers a wave (its last home becomes empty), then $\rho_1$ opening $v_1$ is forcing with reply $g_c:c\mv v_1$ ($\sigma$ is pinned by $\rho_2$), and $\rho_E:v_E\mv c$ is forcing with the reply of the guard of the output's home, or, in the chained form, of the guard of $c'$.
\item If instead $\rho_2:v_2\mv c$, Blue parries with $\sigma:\tau\mv v_2$ (the neighbours of $\tau$ are $v_1$, now Blue, and $v_2$, empty) and the wave is dead.
\item \emph{Pause:} the door-closer enters $c$.
\end{enumerate}
The merge is symmetric in its two inputs.
\end{lemma}

\begin{proof}
As for Lemma~\ref{lem:crossover}, with the neighbour lists: $v_1$: its wire's home, $c$, $\tau$; $v_E$: $c$ and its home (chained form: $c$, $c'$ and $\tau'$); $\tau$: $v_1,v_2$. In the chained form the reply in (b) is still unique: $\tau'$ is pinned by the other input of $M'$, which is at rest, so the only parry is the guard of $c'$.
\end{proof}

A wave entering $M$ from the output side may leave by either input; the evaluator never sends one.

\subsection{Launch and terminals}\label{sec:terminals}

\paragraph{Launch.} Every term $T_j$ has a \emph{launcher}: $\rho_j$ on a target $L_j$ adjacent to the hub $f$ and to one \emph{contest home} $H_{j,a}$ for each literal $a$ of $T_j$. The hub is adjacent to the launchers only. A wire leads from $H_{j,a}$ to the terminal of the literal $a$ (it may have length $0$).

\paragraph{Red-literal terminal.} For a literal ``$r=v$'' the last home of the wire is itself a target $\tau$, adjacent in addition to the pocket vertex $m^v$. (With a wire of length $0$, $\tau$ is the contest home.)

\paragraph{Blue-literal terminal.} For a literal $\ell$ = ``$b=v$'' let $q_\ell=q^{1-v}$, the pocket vertex on which Blue's token makes $\ell$ false. All wires for $\ell$ are merged by merges into one; after the last merge output (or, if there is a single wire, after one extra Red stone on a target) comes a \emph{private home} $h^*_\ell$, and then the \emph{final stone} $\rho_\ell$ on a target $v_\ell$ adjacent to $h^*_\ell$ and $q_\ell$. A \emph{terminal interlock} $\sigma_\ell$ sits on a target $\tau_\ell$ adjacent to $v_\ell$ and $h^*_\ell$ (Figure~\ref{fig:blueterm}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.5]
\draw[line width=0.6pt] (0,0)--(0.5,0.5)--(1,1)--(1.5,1.5)--(2,2)--(2,3)--(2,4)--(2,5);
\draw[line width=0.6pt] (1,0)--(0.5,0.5) (2,0)--(1.5,1.5);
\draw[line width=0.6pt] (0,0)--(0.5,0)--(1,0) (1,1)--(1.5,0)--(2,0);
\draw[line width=0.6pt] (0,0)--(0,-0.6) (1,0)--(1,-0.6) (2,0)--(2,-0.6);
\draw[line width=0.6pt] (0.5,0.5)--(0.28,0.72) (1.5,1.5)--(1.28,1.72) (2,3)--(1.7,3) (2,3)--(2.5,3.5)--(2,4);
\node[rt,label={[lab]left:$z_1=o_0$}] at (0,0) {};
\node[rt,label={[lab]below right:$z_2$}] at (1,0) {};
\node[rt,label={[lab]right:$z_3$}] at (2,0) {};
\node[bs,label={[lab]right:$c_1$}] at (0.5,0.5) {};
\node[bs,label={[lab]right:$c_2$}] at (1.5,1.5) {};
\node[bt,label={[lab]below:$\tau_1$}] at (0.5,0) {};
\node[bt,label={[lab]below:$\tau_2$}] at (1.5,0) {};
\node[rt,label={[lab]right:$o_1$}] at (1,1) {};
\node[rt,label={[lab]right:$o_2$}] at (2,2) {};
\node[bs] at (0.28,0.72) {}; \node[bs] at (1.28,1.72) {};
\node[bs,label={[lab]below right:$h^*_\ell$}] at (2,3) {};
\node[bs] at (1.7,3) {};
\node[rt,label={[lab]left:$v_\ell$}] at (2,4) {};
\node[bt,label={[lab]right:$\tau_\ell$}] at (2.5,3.5) {};
\node[es,label={[lab]right:$q_\ell$}] at (2,5) {};
\node[lab] at (0,-0.75) {$w_1$}; \node[lab] at (1,-0.75) {$w_2$}; \node[lab] at (2,-0.75) {$w_3$};
\end{tikzpicture}
\caption{The terminal of a Blue literal $\ell$ with three wires $w_1,w_2,w_3$ (coming from below), at rest, in the chained form of Section~\ref{sec:layout}: inputs $z_i$, merge centres $c_i$ with door pendants, merge interlocks $\tau_i$, outputs $o_i$, the private home $h^*_\ell$ with its pendant, the final stone on $v_\ell$, the terminal interlock on $\tau_\ell$, and the Blue pocket vertex $q_\ell$ (empty when $\ell$ is true). Conventions as in Figure~\ref{fig:crossover}.}\label{fig:blueterm}
\end{figure}

\begin{lemma}[reads]\label{lem:reads}
The launch and the terminals behave as follows.
\begin{enumerate}[label=(\alph*),nosep]
\item \emph{Launch.} At rest with $f$ empty, $\rho_j:L_j\mv f$ is a wave step; the Blue tokens that can parry are exactly the contest guards of $T_j$, each by $H_{j,a}\mv L_j$, which empties $H_{j,a}$. Afterwards $f$ stays occupied for the rest of the game, unless the blocking guard leaves $L_j$, which loses at once.
\item \emph{Red literal.} When a wave pulls the guard off $\tau$ (its forced reply to the last wave step, or the contest reply for a wire of length $0$), $\tau$ is an empty target; Red wins at once if and only if Red's token is on $m^v$, that is, if and only if the literal is true. If it is false, Red's later flip $m^{1-v}\mv m^v$ is a threat parried by the door-closer $\tau.d\mv\tau$. At rest the guard on $\tau$ is pinned (by the Red stone it guards, or by $\rho_j$).
\item \emph{Blue literal.} When the wave empties $h^*_\ell$, the step $\rho_\ell:v_\ell\mv h^*_\ell$ is a wave step; $\sigma_\ell$ is pinned ($\rho_\ell$ is adjacent to $\tau_\ell$, from $v_\ell$ before and from $h^*_\ell$ after); the only possible parry is Blue's token moving $q_\ell\mv v_\ell$. So Red wins at once if and only if the token is not on $q_\ell$, that is, if and only if $\ell$ is true.
\item \emph{Intrusion.} At rest, if $q_\ell$ is empty ($\ell$ true), $\rho_\ell$ may step $v_\ell\mv q_\ell$. Then $\sigma_\ell$ is free (the neighbours of $\tau_\ell$ are $v_\ell$, empty, and $h^*_\ell$, Blue) and parries by $\tau_\ell\mv v_\ell$. Afterwards $h^*_\ell$ is never entered by a Red token (its neighbours are the merge output, $v_\ell$, $\tau_\ell$ and the pendant; if a later wave pulls the guard off $h^*_\ell$, the output stone has moved away from it and $v_\ell$ is Blue), so the empty target $\tau_\ell$ never gets a Red neighbour. Blue's token of $b$ stays on $q^v$, next to the final stone of the opposite literal, unless a read of the opposite literal moves it onto that literal's final target. So both literals of $b$ read false from then on.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The neighbours of $L_j$ are $f$ and the contest homes. A guard on $L_j$ has $\rho_j$ next to it on $f$. The neighbours of $\rho_j$ on $f$ are $L_j$ and the other launchers, all occupied, so it never leaves $f$. (b) and (c) follow from the neighbour lists as stated. (d) is the intrusion case of Lemma~\ref{lem:invariant}; that it never helps Red is Corollary~\ref{cor:freeze}.
\end{proof}

\section{The Evaluator Lemma}\label{sec:evaluator}

\paragraph{Construction.} The arena $E(\phi)$ consists of the pockets of all variables; the hub; for every term its launcher and contest homes; a wire from every contest home to the terminal of its literal; a crossover $X$ wherever two wires cross; and the merges and terminals of Section~\ref{sec:terminals}. Which wires cross, and in which order, is fixed by the layout of Section~\ref{sec:layout}; what the proof below uses is listed in Section~\ref{sec:structure}. For an assignment $\alpha$ and a player $p$, $\rest(\alpha,p)$ is the rest position with the pocket tokens as $\alpha$ says and $p$ to move. The \emph{corked} arena $\Eo(\phi)$ is $E(\phi)$ with one more vertex $e$, adjacent to $f$ only, and one more Red stone, the \emph{cork}, on $f$ or on $e$; it is used in Section~\ref{sec:otherstarts}.

\begin{lemma}[Evaluator Lemma]\label{lem:evaluator}
For every assignment $\alpha$ and every player $p$ to move, Red wins $\TGp$ on $E(\phi)$ from $\rest(\alpha,p)$ if and only if Red wins $\Lz(\phi)$ from $(\alpha,p)$.
\end{lemma}

\begin{proof}[Proof of ($\Leftarrow$)]
Red copies a winning strategy of $\Lz(\phi)$ with pocket moves and passes. While Red does, Blue's only legal moves are pocket moves, passes, and a terminal guard stepping into an empty Red pocket vertex, which loses at once (Lemma~\ref{lem:reads}(b)); everything else is frozen (Lemmas~\ref{lem:wire}(c), \ref{lem:crossover}(a), \ref{lem:merge}(a)). When $\phi(\alpha)$ is true at a Red turn, Red launches a true term $T_j$. Blue must parry with a contest guard of some literal $a$ (Lemma~\ref{lem:reads}(a)). Red runs the wave along the wire of $(j,a)$: each step is forcing with a unique reply on a plain wire (Lemma~\ref{lem:wire}(a)), through each crossover (Lemma~\ref{lem:crossover}(b); the crossing wire is at rest, since this is the only wave) and through each merge, in the plain or the chained form (Lemma~\ref{lem:merge}(b)). At the terminal the literal is true, because $T_j$ was true at the launch and no pocket token has moved since (Red made only wave steps, Blue only forced replies), so Red wins (Lemma~\ref{lem:reads}(b), (c)). Any other Blue reply on the way does not parry, and Red slides back into the opened target.
\end{proof}

The direction ($\Rightarrow$) takes the rest of this section. Its proof also covers the corked arena $\Eo(\phi)$.

\subsection{Structure of the arena}\label{sec:structure}

The following facts hold for every arena built from the parts of Section~\ref{sec:gadgets} by adding, in any order, wire steps, crossovers between the current ends of two different wires, and merges of two wires of the same Blue literal (in the plain or the chained form), and then the terminals. For the arena of the layout (Table~\ref{tab:neighbours} in Section~\ref{sec:layout}) they can also be read off its neighbour table directly: for a merge output $o_i$, $\inn(o_i)=c_i$ and $\out(o_i)$ is $c_{i+1}$ or $h^*_\ell$; the interlock target $\tau_{i+1}$ is adjacent to $o_i$ and $z_{i+2}$, the two inputs of $M_{i+1}$; the centre $c_i$ has the in-targets $o_{i-1}$ and $z_{i+1}$ and the out-target $o_i$; $\inn(z_i)$ is the last home of the wire $w_i$; and the straight path runs west to east and south to north through each crossover and along the output chain to $h^*_\ell$ and $v_\ell$, meeting each home once. Orient every wire from its contest home to its terminal.

\begin{itemize}[nosep]
\item[(C1)] \emph{Wire targets.} A \emph{wire target} is a target that carries a Red stone at rest and is not a launcher: a wire step, an arm of a crossover, an input or the output of a merge, the extra input stone before a private home, a final stone. Every wire target $y$ has exactly one home before it, $\inn(y)$, and at most one home after it, $\out(y)$; it has none after it if and only if it is a final target $v_\ell$. Its other neighbours are interlock targets and, for $v_\ell$, the pocket vertex $q_\ell$. A launcher $L_j$ has the neighbours $f$ and the contest homes of $T_j$.
\item[(C2)] \emph{Homes.} A home $h$ has its pendant $h.d$, \emph{in-targets} (wire targets $y$ with $\out(y)=h$, or the launcher if $h$ is a contest home) and \emph{out-targets} (wire targets $y$ with $\inn(y)=h$). A plain home has one in-target and at most one out-target; a crossover centre has two of each; a merge centre has two in-targets and one out-target. A home is a target if and only if it is a Red-literal terminal home; then it has no out-target and one more neighbour, a Red pocket vertex. The private home $h^*_\ell=\inn(v_\ell)$ of a Blue literal is a plain home with the single out-target $v_\ell$ and one more neighbour, $\tau_\ell$.
\item[(C3)] \emph{Straight paths.} For an in-target $x$ of a home $h$ let $s(x,h)$ be the out-target of $h$ if $h$ is plain or a merge centre, and the arm opposite to $x$ if $h$ is a crossover centre. The \emph{straight path} from a contest home $H_{j,a}$ is $h_0=H_{j,a},x_1,h_1,x_2,\dots$, with $x_1$ the out-target of $h_0$, $h_i=\out(x_i)$ and $x_{i+1}=s(x_i,h_i)$. It follows the wire of $(j,a)$ and ends at the terminal of the literal $a$. It meets every home at most once: a crossover is built between the current ends of two different wires, so what comes after it on one wire is never before it on the other.
\item[(C4)] \emph{Interlocks.} An interlock target is adjacent to exactly two vertices: two arms of one crossover that are not opposite; or the two inputs of one merge; or, for a terminal interlock $\tau_\ell$, the final target $v_\ell$ and its home $h^*_\ell=\inn(v_\ell)$. So at a crossover or merge centre $h$, an in-target $x$ and a target $y\neq x$, $y\neq s(x,h)$ adjacent to $h$ share exactly one interlock, and the other interlock of $y$ (if any) is shared with $s(x,h)$.
\item[(C5)] \emph{Pockets and hub.} A Red pocket vertex is adjacent to the other vertex of its pocket and to Red-literal terminal homes. A Blue pocket vertex is adjacent to the other vertex of its pocket and to at most one final target: $q_\ell$ to $v_\ell$. The hub is adjacent to the launchers (and to $e$ in $\Eo(\phi)$). Each Blue literal has one final stone.
\end{itemize}

\subsection{Blue's strategy and good positions}\label{sec:sigmaB}

\paragraph{Blue's strategy $\sigma_B$.} After a Red move:
\begin{enumerate}[nosep]
\item if Red threatens a slide into an empty target, play a parry, preferring (a) a terminal interlock, (b) a crossover or merge interlock, (c) a Blue pocket token, (d) a door-closer from its pendant, (e) a guard; at a launch of $T_j$, play the contest guard of an \emph{arena-false} literal of $T_j$: a Red literal $r=v$ with Red's token off $m^v$, or a Blue literal $\ell$ with Blue's token on $q_\ell$ or with $\rho_\ell$ off $v_\ell$;
\item else, if a home is empty and its door-closer is on the pendant, play that door-closer;
\item else, if no launcher has moved, make a \emph{formula move} (below);
\item else pass.
\end{enumerate}
A Blue variable $b$ is \emph{frozen} in a position if a Red stone stands on a pocket vertex of $b$ or Blue's token of $b$ is not in its pocket. Let $\phi_F$ be $\phi$ without the terms that mention a frozen variable, and $\alpha$ the assignment read off the pockets. Write $\Nw(\alpha,p)$ for ``Red does not win $\Lz(\phi_F)$ from $(\alpha,p)$''. A \emph{formula move} is a pass or a flip of a non-frozen Blue variable to an assignment $\alpha'$ with $\Nw(\alpha',\mathrm{Red})$ if $f$ is empty, and with $\Nw(\alpha',\mathrm{Blue})$ if the cork is on $f$.

\paragraph{Regular positions.} A position with Red to move is \emph{regular} if it differs from a rest position only as follows.
\begin{itemize}[nosep]
\item[(R1)] Red's pocket tokens are anywhere in their pockets; in $\Eo(\phi)$ the cork is on $f$ or on $e$.
\item[(R2)] \emph{Intrusions.} There is a set $\cI$ of Blue literals, at most one per variable. For $\ell\in\cI$: $\sigma_\ell$ stands on $v_\ell$, $\tau_\ell$ is empty, and $\rho_\ell$ stands on a pocket vertex of its variable; if Blue's token of that variable is in the pocket, then $\rho_\ell$ is on $q_\ell$ and the token on the other vertex, which is $q_{\bar\ell}$ for the opposite literal $\bar\ell$.
\item[(R3)] \emph{At most one wave.} Either no launcher has moved; or exactly one, $\rho_j$, stands on $f$, and there are a literal $a$ of $T_j$ and an initial piece $h_0,x_1,h_1,\dots,x_k,h_k$ ($k\ge0$) of the straight path from $H_{j,a}$, the \emph{trace}, such that the guard of $h_0$ stands on $L_j$ and, for $1\le i\le k$, the stone of $x_i$ stands on $h_{i-1}$ and the guard of $h_i$ stands on $x_i$. The end $h_k$ is in one of four states:
\begin{itemize}[nosep]
\item \emph{open}: $h_k$ is empty and its door-closer is on the pendant; if $h_k$ is a terminal home with pocket vertex $m$, Red's token is not on $m$;
\item \emph{closed}: $h_k$ holds its door-closer;
\item \emph{turned}: $h_k$ is a centre and holds the stone of a target $y$ adjacent to $h_k$, $y\neq x_k$, $y\neq s(x_k,h_k)$; the interlock shared by $x_k$ and $y$ stands on $y$, and its target is empty;
\item \emph{read}: $s(x_k,h_k)$ is the final target $v_\ell$ of the contested literal $a=\ell$, and $\ell\notin\cI$; $\rho_\ell$ stands on $h_k$, and Blue's token of the variable of $\ell$ stands on $v_\ell$.
\end{itemize}
\item[(R4)] Blue's pocket tokens are anywhere in their pockets, except the one used in state \emph{read}.
\end{itemize}
A regular position is \emph{good} if in addition
\begin{itemize}[nosep]
\item[($\Phi$)] when no launcher has moved: $\Nw(\alpha,\mathrm{Red})$ if $f$ is empty, and $\Nw(\alpha,\mathrm{Blue})$ if the cork is on $f$;
\item[(A)] in state \emph{open}, the contested literal $a$ is arena-false.
\end{itemize}

Condition (A) contains the clause of state \emph{open} about a terminal home: the straight path ends at the terminal of $a$ (C3), so an open terminal home is the terminal home of $a$, a Red literal $r=v$ with pocket vertex $m=m^v$. Condition (A) is needed. A position in state \emph{open} whose contested literal is arena-true is regular and satisfies ($\Phi$) vacuously, and Red wins from it by running the wave. Blue's strategy $\sigma_B$ never reaches such a position, but other Blue replies at a launch do.

\begin{lemma}[regular positions]\label{lem:regular}
In a regular position:
\begin{itemize}[nosep]
\item[(D1)] The empty targets are: $\tau_\ell$ for $\ell\in\cI$; the interlock target used in state \emph{turned}; and $h_k$ in state \emph{open} if it is a terminal home.
\item[(D2)] No empty target has a Red neighbour, so Red has no winning slide.
\item[(D3)] Red's legal moves are: \emph{quiet moves}, namely a move of a Red pocket token, a move of the cork, a move of an intruder $\rho_\ell$ ($\ell\in\cI$) inside its pocket, and a pass; and \emph{wave steps}, namely (a) a launcher into $f$, if no launcher has moved and $f$ is empty; (b) a final stone $\rho_\ell$, standing on $v_\ell$, into $q_\ell$ if $q_\ell$ is empty (an \emph{intrusion}); (c) in state \emph{open}, the stone of a target $y\neq x_k$ adjacent to $h_k$, standing on $y$, into $h_k$. There are no other moves.
\end{itemize}
\end{lemma}

\begin{proof}
(D1) The launcher $L_j$ holds a guard, each $x_i$ a guard, and $v_\ell$ in state \emph{read} the token; every other target is occupied as at rest, except those listed.

(D2) $\tau_\ell$ ($\ell\in\cI$): its neighbours are $v_\ell$, which holds $\sigma_\ell$, and the plain home $h^*_\ell$. A home holds a Red stone only as $h_{i-1}$ (the stone of $x_i$), in state \emph{turned} (a centre), or in state \emph{read}; for $h^*_\ell$ each of these would put $\rho_\ell$ on $h^*_\ell$ (its only out-target is $v_\ell$), but $\rho_\ell$ is in the pocket. The used interlock target of state \emph{turned}: its neighbours $x_k$ and $y$ hold Blue stones. An empty terminal home $h_k$: its neighbours are $x_k$ or $L_j$ (a guard), the pendant, and $m$, which does not hold Red's token.

(D3) A Red stone on its wire target $y$ has the neighbours $\inn(y)$, $\out(y)$, interlock targets, and possibly $q_\ell$. Interlock targets next to a Red stone are occupied, by (D2). All homes are occupied except $h_k$ in state \emph{open}. This gives (b) and (c). A launcher has the neighbours $f$ and contest homes, which are occupied or equal to an open $h_0$, and then the launcher is $\rho_j$, which stands on $f$. Displaced Red stones: $\rho_j$ on $f$ has the neighbours $L_j$ (a guard), the other launchers (stones at rest) and $e$ (the cork: a launch needs $f$ empty, so the cork is on $e$). The stone of $x_i$ on $h_{i-1}$ has the neighbours $h_{i-1}.d$ (its door-closer, at rest), the in-targets of $h_{i-1}$ (a guard on $x_{i-1}$ or on $L_j$; at a centre also a stone at rest) and its out-targets (a guard on $x_i$; at a centre also a stone at rest). In state \emph{turned} the stone on $h_k$ has the neighbours $x_k$ (guard), $y$ (interlock), the other targets at $h_k$ (at rest) and the pendant. In state \emph{read}, $\rho_\ell$ on $h_k$ has the neighbours $x_k$ (guard), $v_\ell$ (token), $\tau_\ell$ ($\sigma_\ell$, as $\ell\notin\cI$) and the pendant. An intruder has the neighbours $v_\ell$ ($\sigma_\ell$) and the pocket vertices, and from the other pocket vertex the final target of $\bar\ell$, which holds $\rho_{\bar\ell}$ or Blue's token.
\end{proof}

\subsection{The invariant}\label{sec:invariant}

\begin{lemma}\label{lem:invariant}
From a good position, after any Red move, $\sigma_B$ has a reply, and it leads to a good position.
\end{lemma}

\begin{proof}
By (D2) the Red move is not a winning slide, and by (D3) it is one of the following.

\emph{A quiet move with no new threat.} A threat needs an empty target with a Red neighbour. The cork's vertices and the Blue pocket vertices are adjacent to no empty target ((C5), (D1): a final target next to an intruder holds a stone). A Red pocket vertex $m$ is adjacent only to terminal homes, and the only empty one can be $h_k$ in state \emph{open}; that case is treated next. So there is no threat. If the state is \emph{open}, rule~2 plays $h_k.d\mv h_k$ and the state is \emph{closed}; (A) then asks nothing, whatever Red's quiet move did to $a$. Otherwise, if a launcher has moved, Blue passes. If no launcher has moved, rule~3 applies and a formula move exists:
\begin{itemize}[nosep]
\item $f$ empty before and after (Red flipped a variable, passed, or moved an intruder): the new assignment $\alpha'$ differs from $\alpha$ by at most one Red flip, so $\Nw(\alpha,\mathrm{Red})$ gives $\Nw(\alpha',\mathrm{Blue})$, hence a Blue move $\beta$ with $\Nw(\alpha'+\beta,\mathrm{Red})$. A flip of a frozen variable changes no term of $\phi_F$ and can be replaced by a pass; a non-frozen variable has its token and an empty vertex in its pocket.
\item The cork on $f$ before and after: $\Nw(\alpha,\mathrm{Blue})$ gives a move $\beta_0$ with $\Nw(\alpha+\beta_0,\mathrm{Red})$; if Red flipped $r$, then $\Nw(\alpha+\beta_0+r,\mathrm{Blue})$, so $\beta_0$ is a formula move for $\alpha+r$; if Red passed, the pass is a formula move.
\item Red unplugged (the cork moved $f\mv e$): $\Nw(\alpha,\mathrm{Blue})$ gives $\beta$ with $\Nw(\alpha+\beta,\mathrm{Red})$.
\item Red re-corked (the cork moved $e\mv f$): $\Nw(\alpha,\mathrm{Red})$ gives $\Nw(\alpha,\mathrm{Blue})$ (by Red's pass), and the pass is a formula move.
\end{itemize}
In each case ($\Phi$) holds again and the position is regular.

\emph{A Red pocket move onto $m$ next to the empty terminal home $h_k$ (state open).} The Blue stones adjacent to $h_k$ are the guard on $x_k$ (or on $L_j$ if $k=0$) and the door-closer on $h_k.d$. The guard does not parry: it would empty $x_k$ next to the stone on $h_{k-1}$ (or $L_j$ next to $\rho_j$). The door-closer parries. It is of class (d), and no parry of class (a)--(c) exists (those stones are not adjacent to $h_k$). The state becomes \emph{closed}.

\emph{A launch of $T_j$.} Then $f$ was empty, so $\Nw(\alpha,\mathrm{Red})$ holds and $\phi_F(\alpha)$ is false. The only threatened target is $L_j$, and the Blue stones adjacent to it are the contest guards of $T_j$ (C1). $T_j$ has an arena-false literal:
\begin{itemize}[nosep]
\item if $T_j$ mentions a frozen variable, take its literal $\ell'$ of that variable. Before a launch every Blue token is in its pocket, so by (R2) either $\ell'\in\cI$, and $\rho_{\ell'}$ is off its target, or $\bar\ell'\in\cI$, and Blue's token is on $q_{\ell'}$;
\item otherwise $T_j$ is a term of $\phi_F$, false under $\alpha$: a false Red literal $r=v$ has Red's token off $m^v$, and a false Blue literal $\ell'$ has Blue's token on $q_{\ell'}$.
\end{itemize}
Let $a$ be the literal $\sigma_B$ chooses. Its guard parries: if $H_{j,a}$ is not a target this is clear; if it is a terminal home, its only possible Red neighbour afterwards is $m^v$, and Red's token is not there. The new position is regular with the trace $h_0=H_{j,a}$, state \emph{open}, and (A) holds by the choice of $a$.

\emph{A wave step (c) by the stone of $y$ into $h_k$ (state open).} Only the target $y$ is threatened. The stone lands on $h_k$; among the empty targets (D1) only $\tau_\ell$, $\ell\in\cI$, is adjacent to a home, namely to $h^*_\ell$, and if $h_k=h^*_\ell$ with $\ell\in\cI$ there is no move (c), because the only out-target $v_\ell$ of $h^*_\ell$ holds $\sigma_\ell$.
\begin{itemize}[nosep]
\item \emph{Straight: $y=s(x_k,h_k)$ (or the out-target of $h_0$), and $y$ is not a final target.} The Blue stones adjacent to $y$ are the guard of $\out(y)$ and the interlocks at $y$. By (C4) these interlocks are shared with targets adjacent to $\inn(y)$ or $\out(y)$ that are neither on the trace nor equal to $y$: arms of the other wire of a crossover, or the other input of a merge. Those targets carry their stones at rest, because the trace is a straight path and meets each centre once (C3). So these interlocks are pinned and do not parry. The guard of $\out(y)$ parries unless $\out(y)$ is a terminal home with Red's token on its pocket vertex $m$. That is excluded by (A): the straight path ends at the terminal of $a$ (C3), so $\out(y)$ is then the terminal home of the Red literal $a$, and $a$ is arena-false. So $\sigma_B$ plays the guard, the only parry; the trace grows by $x_{k+1}=y$, $h_{k+1}=\out(y)$, and the state is \emph{open}. (A) persists: neither move touched a pocket token or a final stone.
\item \emph{Read: $y=s(x_k,h_k)=v_\ell$.} Then $\ell$ is the contested literal $a$ and $\rho_\ell$ was on $v_\ell$, so $\ell\notin\cI$. The Blue stones adjacent to $v_\ell$ are $\sigma_\ell$, which is pinned ($\rho_\ell$ now stands on $h^*_\ell=h_k$ next to $\tau_\ell$), and Blue's token if it is on $q_\ell$. It is, by (A): $a=\ell$ is arena-false and $\rho_\ell$ was on its target. The token parries, class (c), and it is the only parry. State \emph{read}.
\item \emph{Turn: $y\neq s(x_k,h_k)$.} Then $h_k$ is a centre and $k\ge1$. By (C4) $x_k$ and $y$ share an interlock $\sigma$ on a target $\tau$ whose neighbours are $x_k$ (a guard) and $y$ (now empty). So $\sigma:\tau\mv y$ parries: afterwards $\tau$ has two Blue neighbours and $y$ is Blue. The other interlock at $y$, if any, is shared with $s(x_k,h_k)$, which carries its stone at rest, so it is pinned. No parry of class (a) exists ($y$ is not a final target). $\sigma_B$ plays $\sigma$. State \emph{turned}.
\end{itemize}

\emph{An intrusion, wave step (b): $\rho_\ell$ from $v_\ell$ into the empty $q_\ell$.} Only $v_\ell$ is threatened ($q_\ell$ is adjacent to $v_\ell$ and to the other pocket vertex). $\tau_\ell$ has the neighbours $v_\ell$ (now empty) and $h^*_\ell$, which holds no Red stone (as in (D2): only $\rho_\ell$ could stand there). So $\sigma_\ell:\tau_\ell\mv v_\ell$ parries, class (a), and $\sigma_B$ plays it. (R2) holds for $\cI\cup\{\ell\}$: $q_\ell$ was empty, so Blue's token, if it is in the pocket, is on $q_{\bar\ell}$; and $\bar\ell\notin\cI$, since otherwise either the token is in the pocket, and then it is on $q_\ell$ by (R2) for $\bar\ell$, but $q_\ell$ was empty; or the state is \emph{read} for $\ell$ or $\bar\ell$, which needs $\rho_\ell$ or $\rho_{\bar\ell}$ on its home. The trace and its state are unchanged (state \emph{open} stays \emph{open}: it is Red's move), and (A) persists: Red's and Blue's pocket tokens did not move, and a final stone left its target, which can only make a literal arena-false. If no launcher has moved, the frozen set grows by one variable and $\alpha$ is unchanged; $\phi_F$ loses terms, and a Blue strategy that avoids a DNF avoids every sub-DNF, so $\Nw(\alpha,\mathrm{Red})$ and $\Nw(\alpha,\mathrm{Blue})$ persist.
\end{proof}

\begin{corollary}[freezing]\label{cor:freeze}
An intrusion at $\ell$ never helps Red: after $\sigma_B$'s reply the position is good with the variable of $\ell$ frozen, and from then on Blue plays the formula game on the DNF without the terms of that variable. In the arena both literals of that variable are arena-false: $\ell$ because $\rho_\ell$ is off its target; $\bar\ell$ because Blue's token is on $q_{\bar\ell}$ and cannot leave it except to block $v_{\bar\ell}$, or, if the intrusion at $\ell$ came after a read of $\bar\ell$, because $\rho_{\bar\ell}$ is off $v_{\bar\ell}$ (and the token is on $v_{\bar\ell}$).
\end{corollary}

\begin{proof}[Proof of Lemma~\ref{lem:evaluator}, ($\Rightarrow$)]
Let Red not win $\Lz(\phi)$ from $(\alpha,p)$. If $p=\mathrm{Red}$, $\rest(\alpha,\mathrm{Red})$ is good ($\cI=\emptyset$, no wave, $\Nw(\alpha,\mathrm{Red})$). If $p=\mathrm{Blue}$, Blue starts with a formula move, which exists since $\Nw(\alpha,\mathrm{Blue})$ holds, and reaches a good position. By Lemma~\ref{lem:invariant} every later position at Red's turn is good, and by (D2) Red never has a winning slide. So Red does not win $\TGp$. The same argument applies to $\Eo(\phi)$ with the cork on $f$: $\rest(\alpha,\mathrm{Red})$ is good if $\Nw(\alpha,\mathrm{Blue})$.
\end{proof}

\begin{remark}[why each part is there]\label{rem:parts}
Each part removes a Red win that $\Lz(\phi)$ does not have; the negative controls of Appendix~\ref{app:checks} find these wins when the part is removed. Without door-closers, Red pauses a wave at a false Red literal, flips it and resumes. With a private exit per launcher instead of one hub, Red launches a false term, flips with a threat, and launches again. Without merging all wires of a Blue literal, an intrusion at one occurrence freezes the variable at ``true'' for the other occurrences. Without the terminal interlock, an intrusion is parried by a guard and starts a wave backwards, a launch that does not use the hub. Without the private last home, the used interlock leaves an empty target next to a home that Red enters later.
\end{remark}

\begin{remark}[why a Lose game]\label{rem:whylose}
In Stockmeyer and Chandra's game $G_6$ \cite{sc79}, as stated by Hearn \cite[\S6.2.1, p.~58]{hea06}, a player wins when his own move makes a formula true. On a board the opponent moves before the first evaluation move and can flip a variable, and a re-encoding of the formula cannot make it robust to one reply. In the Lose game the formula is checked after the loser's move, so the winner starts the evaluation on his own turn. With a CNF, Red would have to choose a literal in every clause, through a chain of merges with a pause point after each choice; with a DNF, Red chooses a term (which launcher), Blue chooses a literal (which contest guard), and one read decides. Only one wave ever runs, so a crossover that passes one wave suffices. This is motivation, not part of the proof.
\end{remark}

\section{The layout and the proof of Theorem~\ref{thm:main}}\label{sec:layout}

\subsection{The arena}\label{sec:arena}

Let $\phi=T_1\vee\dots\vee T_m$ with $k=\max_j|T_j|$, Red variables $r_1,\dots,r_{n_r}$ and Blue variables $b_1,\dots,b_{n_b}$. An \emph{occurrence} $w=(j,a)$ is a literal $a$ of $T_j$; there are $W=\sum_j|T_j|\le mk$ of them, $W_b$ of them Blue. The \emph{group} of a literal is the set of its occurrences. Every occurrence has a wire. Table~\ref{tab:neighbours} lists the vertices of $E(\phi)$ and their neighbours. The crossovers are those of Section~\ref{sec:orders}; no plain wire step is used.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright}p{3.3cm}>{\raggedright}p{1.9cm}>{\raggedright\arraybackslash}p{10.2cm}@{}}
\toprule
class & new vertices & neighbours\\
\midrule
hub $f$ (empty) & $1$ & $L_1,\dots,L_m$\\
launcher $L_j$ (Red, target) & $m$ & $f$; the contest homes $H_w$ of $T_j$\\
contest home $H_w$ & $2$ per occurrence (with $H_w.d$) & $L_j$; $H_w.d$; the next vertex of the wire of $w$\\
crossover $X$ & $14$ per crossing & $c$: $v_W,v_S,v_E,v_N,c.d$. $v_W$: incoming home of wire $a$, $c$, $\tau_{NW}$, $\tau_{SW}$. $v_S$: incoming home of wire $b$, $c$, $\tau_{SW}$, $\tau_{SE}$. $v_E$: $c$, $h_E$, $\tau_{NE}$, $\tau_{SE}$. $v_N$: $c$, $h_N$, $\tau_{NW}$, $\tau_{NE}$. $\tau_{XY}$ (Blue, target): $v_X$, $v_Y$. $h_E$, $h_N$ (homes): $v_E$ resp.\ $v_N$, own pendant, next vertex of the wire\\
Red terminal, occurrence of $r_\nu=v$ & $0$ & the last home of the wire ($H_w$, or an $h_E$ or $h_N$) is made a target and joined to $m_\nu^v$\\
Blue terminal of $\ell=(b_\nu=v)$, occurrences $w_1,\dots,w_s$ & $5s$ & $z_i$ (Red, target): the last home of $w_i$, and merge vertices. With $o_0:=z_1$, for $i=1,\dots,s-1$ the merge $M_i$ has the inputs $o_{i-1},z_{i+1}$; its home $c_i$: $o_{i-1},z_{i+1},o_i,c_i.d$; its interlock target $\tau_i$ (Blue): $o_{i-1},z_{i+1}$; its output $o_i$ (Red, target): $c_i$, then $c_{i+1}$ and $\tau_{i+1}$, or $h^*_\ell$. Private home $h^*_\ell$: $o_{s-1}$, $h^*_\ell.d$, $v_\ell$, $\tau_\ell$. Final target $v_\ell$ (Red): $h^*_\ell$, $\tau_\ell$, $q_\ell=q_\nu^{1-v}$. Terminal interlock target $\tau_\ell$ (Blue): $v_\ell$, $h^*_\ell$\\
pockets & $2(n_r+n_b)$ & $m_\nu^0-m_\nu^1$; $m_\nu^v$ also: the terminal homes of the group of $r_\nu=v$. $q_\nu^0-q_\nu^1$; $q_\nu^u$ also: $v_\ell$ of the literal $\ell=(b_\nu=1-u)$, if it occurs\\
\bottomrule
\end{tabular}
\caption{The vertices of $E(\phi)$ and their neighbours. Every home carries a guard and has a pendant with a door-closer.}\label{tab:neighbours}
\end{table}

Degrees: $\deg f=m$; $\deg L_j=|T_j|+1$; $\deg m_\nu^v=1+(\text{size of the group of }r_\nu=v)\le m+1$, since no variable occurs twice in a term; $\deg q_\nu^u\le2$, since all wires of a Blue literal are merged before $v_\ell$; every other vertex has degree at most $5$. $E(\phi)$ is a simple graph.

\subsection{Orders and crossings}\label{sec:orders}

The \emph{group order} sorts the occurring literals by (Red before Blue, variable index, value). The \emph{top order} of the wires sorts them by (group, $j$), and the \emph{bottom order} by ($j$, group). The tracks are $1,\dots,W$; wire $w$ starts on track $\beta(w)$, its bottom rank, and must end on track $\sigma(w)$, its top rank. \emph{Bubble sort:} at level $\lambda=1,2,\dots$ take the leftmost pair of adjacent tracks $(i_\lambda,i_\lambda+1)$ whose wires are in the wrong top order and swap them; stop when there is none. Each swap is a crossover $X$ between the current ends of the two wires; the wire on track $i_\lambda$ is wire $a$ and the one on track $i_\lambda+1$ is wire $b$ of Figure~\ref{fig:crossover}.

A swap reverses one out-of-order adjacent pair and changes the relative order of no other pair, and a pair in top order is never swapped. So the number of levels is the number $C$ of inversions of $\sigma\circ\beta^{-1}$, each pair of wires crosses at most once, and every crossing is between exactly two wires. Two wires of one term have the same relative order at the bottom and at the top: both orders sort the wires of $T_j$ by group, and the literals of a term lie in distinct groups because no variable occurs twice in a term. Two wires of one group likewise keep their order, since both orders sort them by $j$. Hence only wires of different terms and different literals cross, and
\[
C\le\sum_{j<j'}|T_j|\cdot|T_{j'}|\le k^2\,\frac{m(m-1)}2.
\]

\subsection{The drawing}\label{sec:drawing}

Let $Y_0:=C+1$ and $Y_{\mathrm{top}}:=Y_0+W+3$. Table~\ref{tab:coords} places every vertex; every coordinate is a multiple of $1/6$, and every edge is a polyline with at most two bends.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright}p{3.4cm}>{\raggedright\arraybackslash}p{12.2cm}@{}}
\toprule
part & placement\\
\midrule
bottom & $f=((W+1)/2,-2)$; $L_j=(\text{mean of }\beta\text{ over the occurrences of }T_j,\,-1)$; $H_w=(\beta(w),0)$; straight edges\\
wires & a wire runs vertically on its current track. At its crossing level $\lambda$ (tracks $i=i_\lambda$ and $i+1$) it leaves its track at height $\lambda-\frac12$, runs straight to its in-port, and from its out-port straight to its new home at height $\lambda+\frac12$ on the other track. After its last level it runs up its track to height $Y_0$\\
crossover at level $\lambda$ & $c=(i+\frac12,\lambda)$; $v_W,v_S,v_E,v_N=c+(-\frac16,-\frac16),(\frac16,-\frac16),(\frac16,\frac16),(-\frac16,\frac16)$; $\tau_{NW},\tau_{SE},\tau_{SW},\tau_{NE}=c+(-\frac13,0),(\frac13,0),(0,-\frac13),(0,\frac13)$; $c.d=c+(0,-\frac16)$. The wire from track $i$ is wire $a$ (in at $v_W$, out at $v_E$ to $h_E=(i+1,\lambda+\frac12)$); the wire from track $i+1$ is wire $b$ (in at $v_S$, out at $v_N$ to $h_N=(i,\lambda+\frac12)$). Gadget edges straight\\
door pendants & contest homes, $h_E$, $h_N$, $h^*_\ell$: $x.d=x+(-\frac16,0)$ (no other edge at these homes is horizontal); $c.d$ as above; $c_i.d$ below\\
Red group of $r_\nu=v$ on tracks $p,\dots,p+s-1$ & $m_\nu^v=(p+(s-1)/2,\,Y_0+1)$, joined straight to the points $(x,Y_0)$ where its wires end\\
Blue group of $b_\nu=v$ on tracks $p,\dots,p+s-1$ & $z_i=(p+i-1,Y_0)$; for $1\le i\le s-1$: $c_i=(p+i-\frac12,Y_0+i-\frac12)$, $o_i=(p+i,Y_0+i)$, $\tau_i=(p+i-\frac12,Y_0)$, $c_i.d=c_i+(-\frac16,\frac16)$; $h^*_\ell=o_{s-1}+(0,1)$, $h^*_\ell.d=h^*_\ell+(-\frac16,0)$, $v_\ell=h^*_\ell+(0,1)$, $\tau_\ell=h^*_\ell+(\frac12,\frac12)$, $q_\nu^{1-v}=v_\ell+(0,1)$; straight edges\\
pocket edges & if both pocket vertices are placed above: up from the left one to $Y_{\mathrm{top}}$, across, down to the right one. A pocket vertex with no other neighbour sits one unit above its partner. The $k'$-th variable that occurs nowhere has the pocket edge $[W+2k',W+2k'+1]\times\{0\}$\\
\bottomrule
\end{tabular}
\caption{The layout $D(\phi)$.}\label{tab:coords}
\end{table}

\emph{Rotation systems}, counter-clockwise, read off the coordinates: $f$: $L_m,\dots,L_1$. $L_j$: $f$, then its contest homes from right to left. $H_w$: wire, $H_w.d$, $L_j$. A crossover centre $c$: $v_E,v_N,v_W,c.d,v_S$; this is the picture of Figure~\ref{fig:crossover} turned by $45^\circ$ counter-clockwise: $X$ is the $3\times3$ grid graph ($c$ in the middle, the ports at the side midpoints, the interlocks at the corners) drawn as a diamond, and wire $a$ runs west to east and wire $b$ south to north, both straight through, as Lemma~\ref{lem:crossover}(b) needs. $v_W$: $c,\tau_{NW}$, incoming wire, $\tau_{SW}$, and the other ports by the symmetry of the diamond. $m_\nu^v$: pocket edge, then its terminal homes from left to right. $q_\nu^u$: pocket edge, then $v_\ell$ (if any). A merge home $c_i$: $o_i,c_i.d,o_{i-1},z_{i+1}$. $v_\ell$: $q_\ell,h^*_\ell,\tau_\ell$.

\begin{lemma}[layout]\label{lem:layout}
$D(\phi)$ is a planar polyline drawing of $E(\phi)$, computable in polynomial time. Every crossing of two wires is a crossover; no wire meets a pocket edge, a hub edge, a merge or a terminal. $E(\phi)$ has
\[
|V(E(\phi))|=2(n_r+n_b)+1+m+2W+5W_b+14C\le2(n_r+n_b)+1+m+7m^2k^2
\]
vertices and at most $3|V|-6$ edges.
\end{lemma}

\begin{proof}
\emph{Planarity.} Consider the zones $Z_0=\{y\le0\}$, the slabs $S_\lambda=\{\lambda-\frac12\le y\le\lambda+\frac12\}$ ($1\le\lambda\le C$), the band $\{C+\frac12\le y\le Y_0\}$ and $Z_{\mathrm{top}}=\{y\ge Y_0\}$.
\begin{itemize}[nosep]
\item $Z_0$. The star at $f$ lies in $-2\le y\le-1$ and ends at distinct points of $y=-1$. The occurrences of a term have consecutive $\beta$, and $L_j$ lies above their range; so for $j<j'$ both ends of a segment $L_jH_w$ lie strictly left of both ends of a segment $L_{j'}H_{w'}$, and the first is strictly left of the second at every height. Pendants lie on $y=0$ within $x\in[\frac56,W]$, where the other edges meet $y=0$ only at integers (unused pockets lie at $x\ge W+2$).
\item $S_\lambda$. Wires not on the tracks $i,i+1$ are vertical segments at other integers. All else in $S_\lambda$ lies in the box $[i,i+1]\times[\lambda-\frac12,\lambda+\frac12]$: the diamond $|x-i-\frac12|+|y-\lambda|\le\frac13$ carrying the grid (the outer $8$-cycle on the boundary, the four inner edges on the half-diagonals), $c.d$ at the centre of its lower square face, and four stubs on the box's diagonals from the corners to the ports, outside the diamond. That is a plane drawing. The box meets the rest only at its corners (points of the two wires; the top corners are $h_N$ and $h_E$). Adjacent slabs share only the line $y=\lambda+\frac12$, which carries only points of tracks and horizontal pendants of homes.
\item The band: vertical segments.
\item $Z_{\mathrm{top}}$. Groups occupy the disjoint strips $p-\frac12<x\le p+s-\frac12$. A Red strip holds a fan from $m_\nu^v$ to points of $y=Y_0$. In a Blue strip, the spine $z_1=o_0,c_1,o_1,\dots,c_{s-1},o_{s-1}$ lies on the diagonal $y-Y_0=x-p$; the leg $z_{i+1}c_i$ lies below it with $x\in[p+i-\frac12,p+i]$, and these ranges are disjoint; the edges of $\tau_i$ lie below the spine with $x\in[p+i-1,p+i]$ and meet the spine and the legs only at their ends (at $x=p+i-1$ the edge of $\tau_i$ is at $o_{i-1}$ and the leg of $c_{i-1}$ at $z_i$; at $x=p+i-\frac12$ the edge of $\tau_i$ is at $\tau_i$ and the leg of $c_i$ at $c_i$); the pendants $c_i.d$ lie above the spine, and $h^*_\ell,v_\ell,\tau_\ell,q_\ell$ above $o_{s-1}$. The pocket polylines have their horizontal parts at height $Y_{\mathrm{top}}$ over disjoint $x$-ranges (the two groups of a variable are consecutive in the group order), and their vertical parts above their end vertices, where the strip is empty.
\end{itemize}
\emph{The two pocket vertices of a variable.} The groups of $r_\nu=0$ and $r_\nu=1$ are consecutive in the group order, so their tracks form two adjacent disjoint intervals. The fan of $m_\nu^0$ lies in the strip of the first, the fan of $m_\nu^1$ in the strip of the second, and the pocket edge runs above both. Neither fan separates the other pocket vertex from anything it is joined to. For Blue variables each $q_\nu^u$ has at most one neighbour besides its partner.

\emph{Pendants and interlocks.} Every door pendant is a segment of length $\frac16$ inside a face at its home ($c.d$ inside the lower square face of the diamond, $c_i.d$ above the spine, the others to the left). The interlocks of $X$ are corners of the diamond, each on the square face $c\,v_X\,\tau_{XY}\,v_Y$; the merge interlock $\tau_i$ lies in the face below the spine between the legs of $c_{i-1}$ (track $p$ for $i=1$) and $c_i$; the terminal interlock $\tau_\ell$ lies in the triangle to the right of $h^*_\ell v_\ell$.

\emph{Size.} Pockets, $f$, launchers, contest homes with pendants, Blue terminals ($s+4(s-1)+4=5s$ for a group of size $s$) and crossovers ($14$ each) give the count; Red terminals add nothing. With $W\le mk$ and Section~\ref{sec:orders}, $2W+5W_b+14C\le7W+14C\le7mk+7k^2m(m-1)\le7m^2k^2$. A simple planar graph has at most $3|V|-6$ edges.

\emph{Wire length.} Consecutive gadgets on a wire share exactly one home: the contest home is the incoming home of the first crossover (or is itself the Red terminal, or the predecessor of $z_i$); the out-home of a crossover is the in-home of the next one; the last out-home is the Red terminal target or the predecessor of $z_i$. This is within the gadget lemmas: Section~\ref{sec:terminals} allows wires of length $0$ and Red terminal homes equal to contest homes, and the proof of Lemma~\ref{lem:crossover}(c) only uses that the other neighbour of the outer home is occupied by the reply of the previous step, which holds when that neighbour is a plain wire target, the out-port of an earlier crossover, or the launcher. Plain steps may be added anywhere (a subdivision), with no effect on planarity.
\end{proof}

For the corked arena of Section~\ref{sec:otherstarts}, the pendant $e=f+(0,-1)$ of each copy lies in the outer face below $f$, and copy $i$ is translated by $(i\,(W+4+2(n_r+n_b)),0)$, which separates the bounding boxes; $D(\phi)$ lies in $[0,W+4+2(n_r+n_b)]\times[-3,C+W+4]$.

\subsection{Straight lines and pin gadgets}\label{sec:straight}

\begin{lemma}[straight-line drawing]\label{lem:fpp}
Every arena $A$ of this section ($E(\phi)$, or a disjoint union of corked copies) has a planar straight-line drawing with integer coordinates in $[0,2n]\times[0,n]$, $n=|V(A)|$, computable in polynomial time.
\end{lemma}

\begin{proof}
De Fraysseix, Pach and Pollack proved that every plane graph with $n\ge3$ vertices has a straight-line embedding on the $(2n-4)\times(n-2)$ grid, computable in polynomial time \cite{fpp90} (see \cite[\S7.4.3, p.~240]{dg13}). We use only this statement; any polynomial-time straight-line drawing with rational coordinates of polynomial size would do, since $\TGp$ is a game on a graph and the drawing chosen is irrelevant. The input conditions are met as follows. $A$ is simple. An embedding is given by the rotation system of $D(\phi)$, read off the coordinates in polynomial time (a planar embedding is a rotation scheme \cite[\S1.2.1, pp.~2--3]{pat13}), or by any linear-time planarity algorithm \cite[\S1.4, p.~10]{pat13}, \cite{ht74}. $A$ may be disconnected (a variable that occurs nowhere has a separate pocket, and the corked arena is a disjoint union): we draw each component with at least $3$ vertices by the theorem, the others (single pocket edges) by hand, and translate the drawings by integer vectors into disjoint boxes side by side. If a version of the theorem for maximal plane graphs is used, we first add edges to each component while it stays planar ($O(n^2)$ candidate edges, one linear-time planarity test each); a maximal planar simple graph on at least $3$ vertices is a triangulation; we draw it and delete the added edges, and a subdrawing of a planar straight-line drawing is one.
\end{proof}

\begin{lemma}[pin discs]\label{lem:discs}
Let $A$ have a planar straight-line drawing with integer coordinates in $[0,Z]$, and let $t$ be a vertex. Then the pin gadget $\Pin(t)$ can be drawn with rational coordinates of polynomial bit size inside the open disc of radius $\rho=1/(4Z)$ about $t$, with $R_t$ and $P_t$ collinear with middles $a$ and $b$, so that the arena with all its gadgets is a planar straight-line drawing.
\end{lemma}

\begin{proof}
The open disc of radius $\rho$ about $t$ contains no other vertex and meets no edge not incident to $t$: for a lattice point $p$ off a segment $qr$ with lattice endpoints, $\mathrm{dist}(p,qr)\ge1$ if $p,q,r$ are collinear, and otherwise $\mathrm{dist}(p,qr)\ge2\cdot\mathrm{area}(pqr)/|qr|\ge1/(\sqrt2Z)$. One of the directions $d=(1,j)$, $0\le j\le\deg t$, is the direction of no arena edge at $t$, since an edge direction equals at most one of them; put $d^\perp=(-d_y,d_x)$ and $\mu_0=1/(2Z(\deg t+1))$. An edge $e$ at $t$ that is not opposite to $d$ makes an angle $\theta$ with $d$ where $\tan\theta\ge\sin\theta\ge1/(|d||e|)>\mu_0$ (as $|d|\le\deg t+1$ and $|e|\le\sqrt2Z$), or $\theta\ge\pi/2$. So the convex cone $K=\{t+\lambda(d+\mu d^\perp):\lambda\ge0,\ |\mu|\le\mu_0\}$ meets the edges at $t$ only at $t$, and $K\cap\mathrm{disc}(t,\rho)$ meets the arena drawing only at $t$. With $\varepsilon=1/(32Z(\deg t+1))$ put
\[
a=t+\varepsilon d,\quad c=t+2\varepsilon d,\quad b=a+\varepsilon(d+\mu_0d^\perp),\quad b'=a+2\varepsilon(d+\mu_0d^\perp),\quad s=a+\varepsilon(d-\mu_0d^\perp).
\]
All lie in $K$ within $4\varepsilon|d|<\rho$ of $t$; $R_t=(t,a,c)$ and $P_t=(a,b,b')$ are collinear with middles $a$ and $b$ (ratio $2$ in step~(2) of Lemma~\ref{lem:T1}); the four edges at $a$ leave in four distinct directions; and all gadget edges lie in $K$. Discs of distinct targets are disjoint ($\rho<\frac12$). A drawing with rational coordinates is first scaled by a common denominator and translated.
\end{proof}

\emph{Accidental collinearity.} The drawing $\Gamma_0$ of the arena with its gadgets may contain collinear arena paths of length two (straight-line grid drawings put many vertices on common grid lines), and a collinear path $(u,t,a)$ at a target when $d$ is opposite to an arena edge $tu$. These are paths of length two not in $\cD=\{R_t,P_t:t\in T\}$, and Lemma~\ref{lem:T1} treats every such path, whatever $\Gamma_0$ does with it: in its step~(4), $\varepsilon$ is taken below every nonzero root of every $h_j$, so $h_j(0)=0$ (a path collinear in $\Gamma_0$) is allowed. Condition (P) concerns only $\cD$, with the private vertices $c$ and $b'$. The number $K\le\sum_v\deg(v)^2$ of paths stays polynomial although $\deg f=m$ and $\deg m_\nu^v\le m+1$ (one more at a target for its gadget), and Lemma~\ref{lem:T1} uses no connectivity. No collinearity is asked of the arena: every line is $R_t$ or $P_t$ of a pin gadget, or a row of the punisher.

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:proofmain}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Membership in $\EXPTIME$ is Proposition~\ref{prop:member}. For hardness let $\Pi\in\EXPTIME$ and $w$ an input. Compute $(\phi_w,\alpha_w)$ by Theorem~\ref{thm:sfl}; no term of $\phi_w$ repeats a variable and none is empty. Build $E(\phi_w)$ (Table~\ref{tab:neighbours}), its straight-line drawing (Lemma~\ref{lem:fpp}), and the board $\Board(E(\phi_w),T,R_0,B_0,\mathrm{Blue})$ of Definition~\ref{def:board} at $\rest(\alpha_w)$, with its GMG drawing (Lemmas~\ref{lem:reduction} and~\ref{lem:discs}); here $T$ is the set of targets of $E(\phi_w)$, and $R_0$, $B_0$ are its Red and Blue tokens at rest. The Red tokens at rest stand on targets (launchers and wire targets), which is why we need $\TGp$ and not only $\TG$. The following are equivalent:
\begin{enumerate}[label=(\roman*),nosep]
\item Red can force a win in \Prob{GMG-Win} on the board;
\item Red wins $\TGp$ on $E(\phi_w)$ from $\rest(\alpha_w,\mathrm{Blue})$ (by Lemma~\ref{lem:reduction});
\item Red wins $\Lz(\phi_w)$ from $(\alpha_w,\text{Blue to move})$ (by Lemma~\ref{lem:evaluator});
\item $w\in\Pi$ (by Theorem~\ref{thm:sfl}).
\end{enumerate}
The map from $w$ to the board and its drawing is computable in time polynomial in $|w|$: $\phi_w$ has polynomial size (Theorem~\ref{thm:sfl}), $E(\phi_w)$ has polynomially many vertices (Lemma~\ref{lem:layout}), its straight-line drawing is computed in polynomial time (Lemma~\ref{lem:fpp}), and so are the gadgets, the perturbation of Lemma~\ref{lem:T1}, and the pockets and punisher drawn far away (Lemma~\ref{lem:reduction}). The board has no stones in hand, Blue is to move, and $p^*=\mathrm{Red}$.
\end{proof}

\begin{remark}[Red to move]\label{rem:redfirst}
Lemmas~\ref{lem:reduction} and~\ref{lem:evaluator} hold for either player to move. With the second start of Theorem~\ref{thm:sfl}, $(\alpha'_w,\text{Red to move})$ with $\phi_w(\alpha'_w)$ false, the same chain gives the equivalence for the board at $\rest(\alpha'_w)$ with Red to move.
\end{remark}

\begin{remark}[general DNFs]\label{rem:normal}
For a general DNF, merge repeated literals in a term and delete terms that contain a variable with both signs; this changes neither $\phi$ nor $\Lz(\phi)$. The Evaluator Lemma does not need it (a term with a repeated literal just has two wires to the same literal), but the layout uses that no term repeats a variable. A term with no literals gives a launcher without contest homes, and Red wins by launching it, as $\Lz(\phi)$ says when $\phi\equiv\mathrm{true}$ and it is Red's turn; a formula with no terms gives an arena without launchers, which Red never wins. The computer checks of Appendix~\ref{app:checks} were run on normalized formulas.
\end{remark}

\subsection{Other start positions: corked copies}\label{sec:otherstarts}

$\Lz(\phi)$ and Single-formula Flip-Zero-Or-One Lose agree from every start with Blue to move, and from every start with Red to move and $\phi(\alpha_0)$ false (Section~\ref{sec:lazy}). These are the starts of Theorem~\ref{thm:sfl}, so the proof of Theorem~\ref{thm:main} needs nothing more. The remaining start, Red to move with $\phi(\alpha_0)$ true, is not a position of the lazy game: Chung's game does not end there, while on $E(\phi)$ Red would launch at once. It is the start that the printed proof of \cite[Thm.~21]{chu26} prescribes (Section~\ref{sec:intro}), and it is not needed for hardness. The following covers it anyway, so that Chung's game can be used as a black box over all starts.

For an assignment $\alpha_0$ let $\Fl(\alpha_0)$ be the set of assignments obtained by flipping one Red variable, together with $\alpha_0$ itself (a pass). Player~II wins Chung's game from $(\alpha_0,\text{II to move})$ if and only if Red wins $\Lz(\phi)$ from $(\alpha_1,\text{Blue to move})$ for some $\alpha_1\in\Fl(\alpha_0)$. For every $\alpha_1^{(i)}\in\Fl(\alpha_0)$ take a copy $\Eo_i$ of the corked arena $\Eo(\phi)$ at $\rest(\alpha_1^{(i)})$ with its cork on the hub $f_i$; the arena is the disjoint union of the copies, Red to move.

\begin{lemma}[corked copies]\label{lem:corked}
Red wins $\TGp$ on the corked copies if and only if Red wins $\Lz(\phi)$ from $(\alpha_1^{(i)},\text{Blue to move})$ for some $i$.
\end{lemma}

\begin{proof}
($\Leftarrow$) Red unplugs copy $i$ (the cork moves $f_i\mv e_i$) and from then on moves only in $\Eo_i$. Every Blue move outside $\Eo_i$ is a pass in $\Eo_i$. After the unplug, $\Eo_i$ is $E(\phi)$ at $\rest(\alpha_1^{(i)})$ with Blue to move, plus the cork on $e_i$, which is adjacent to $f_i$ only and plays no part. Red's strategy from the proof of Lemma~\ref{lem:evaluator} ($\Leftarrow$) wins there against all Blue moves in $\Eo_i$ and passes: it copies a winning strategy of $\Lz(\phi)$, in which a Blue pass is a legal move, and during the wave any Blue move that is not the forced reply lets Red slide back.

($\Rightarrow$) Suppose $\Nw(\alpha_1^{(i)},\mathrm{Blue})$ for all $i$. Blue answers every Red move by $\sigma_B$ in the copy where Red moved, and a Red pass by a pass. Each copy starts good (proof of Lemma~\ref{lem:evaluator}, corked case). A Red move in copy $i$ and Blue's reply in copy $i$ lead copy $i$ to a good position (Lemma~\ref{lem:invariant}, which does not use what happens elsewhere), and leave the other copies as they were. So at every Red turn every copy is good, and by (D2) Red has no winning slide in any copy; a winning slide lies inside one copy.
\end{proof}

The corked union has $(n_r+1)(|V(E(\phi))|+1)$ vertices, and Lemma~\ref{lem:fpp} and Lemma~\ref{lem:T1} apply to it as to $E(\phi)$.

\paragraph{Acknowledgment and AI assistance.}
Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, wrote and ran the computer checks, drafted this paper, and searched for precedents.

\appendix

\section{The lazy formula game from a fixed start: proof of Theorem~\ref{thm:sfl}}\label{app:sfl}

The chain is: alternating polynomial space (Chandra, Kozen and Stockmeyer) $\to$ a one-tape normal form (Lemma~\ref{lem:nf}) $\to$ Chung's latch game (Lemma~\ref{lem:latch}) $\to$ an obligation game with single flips (Lemmas~\ref{lem:forcing} and~\ref{lem:sweep}) $\to$ the lazy game, through Chung's escape gadget (Lemma~\ref{lem:escape}). The constructions of the last three steps are Chung's \cite{chu26}; the fixed start, the Red-owned list entries, the window formula and the proofs are ours. In this appendix $w$ is the input word, and letters such as $a$, $t_i$, $u_i$ denote variables of the formula games.

\subsection{Games and the facts used about them}\label{app:games}

\paragraph{Obligation game $G(\phi_B,\phi_R)$.} This is Chung's Partizan-formula Flip-Zero-Or-One Lose game \cite[Def.~1, p.~18; p.~27]{chu26} with draws counted for Player~I. Moves are as in $\Lz(\phi)$. Blue loses if $\phi_B$ is true after a Blue move; Red loses if $\phi_R$ is true after a Red move; an infinite play is a Blue win. The start position itself is not tested.

\paragraph{Latch game} \cite[Def.~19, p.~29]{chu26}, with a fixed start. Blue owns $x=(x_1,\dots,x_n)$ and $\tilde x=(\tilde x_1,\dots,\tilde x_n)$, Red owns $y$; $\varphi_1$ is a DNF over $x,\tilde x,y$. A Red turn sets $y$ to either value. A Blue turn first sets $\tilde x:=x$ and then sets $x$ to any vector; Blue loses if $\varphi_1(x,\tilde x,y)$ is true after its turn. \emph{Start: $x=x^0$, Red moves first} (the initial $\tilde x$ and $y$ are overwritten before they are read). An infinite play is a Blue win. Chung's definition fixes neither the start values nor the first mover.

\paragraph{Attractor fact.} Each game here has finitely many positions, and Red's objective is to reach a set of terminal positions. Red's winning set is the least set $W$ that contains Red's targets, every Red position with some move into $W$, and every Blue position all of whose moves lead into $W$; Red wins from $W$ within a bounded number of moves, and from every position outside $W$ Blue has a positional strategy that keeps play outside $W$ forever. The proofs below transfer strategies and use only this.

\subsection{The base problem}\label{app:base}

We use the following from \cite{cks81} (journal pages). An alternating Turing machine has a read-only input tape with endmarkers and $k$ work tapes; each state is universal, existential, negating, accepting or rejecting (Def.~2.1, p.~116, and p.~117). Accepting and rejecting configurations have no successors, universal and existential ones at least one (Def.~2.3, p.~117). Configurations are labelled in $\{0,\bot,1\}$ by the least fixed point $l^*$ of an operator $\tau$ (conjunction at universal, disjunction at existential, $1$ at accepting and $0$ at rejecting configurations), and $M$ accepts $x$ if and only if $l^*$ of the initial configuration is $1$ (Def.~2.4, p.~118). $\APSPACE=\bigcup_c\mathrm{ASPACE}(n^c)$ (Def.~2.5, p.~120). Negating states can be removed with the language and the space bound preserved, by a construction that replaces each configuration $\alpha$ by $\alpha^+$ or $\alpha^-$ with the same successor relation (Thm.~2.5, p.~120; construction p.~121). If $S(n)\ge\log n$ is constructible in space $S(n)$ and $M$ accepts in space $S(n)$, there is an equivalent machine $N$ whose computation paths on $x$ all have length at most $c^{S(|x|)}$ and whose reachable configurations all have space at most $S(|x|)$ (Thm.~2.6(b), p.~121). Finally $\EXPTIME=\APSPACE$ (Cor.~3.6, p.~122, from Thms.~3.3--3.4 and Cor.~3.5).

\paragraph{Normal-form machines.} An \emph{NF machine} is a one-tape alternating machine $M$ with tape cells $1,\dots,s$, an endmarker $\vdash$ in cell $1$ and $\dashv$ in cell $s$ that are never overwritten or crossed; states $Q=Q_\exists\sqcup Q_\forall$ with a set $H\subseteq Q_\forall$ of halting states; for $q\notin H$, each tape symbol $\beta$ and each choice bit $i\in\{0,1\}$ one transition $\delta_i(q,\beta)=(q',\beta',d)$ with $d\in\{-1,0,+1\}$, where $\delta_i(q,\vdash)=(q',\vdash,d)$ with $d\neq-1$ and $\delta_i(q,\dashv)=(q',\dashv,d)$ with $d\neq+1$; \emph{strict alternation}: $q'$ has the other type than $q$; and a start state in $Q_\exists$. $\Succ_i(C)$ is the configuration after applying $\delta_i$; a configuration with state in $H$ has no successor. $\Acc(M)$ is the least set $\mathcal A$ of configurations such that (A1) every configuration with state in $H$ is in $\mathcal A$; (A2) an $\exists$ configuration with $\Succ_0$ or $\Succ_1$ in $\mathcal A$ is in $\mathcal A$; (A3) a $\forall$ configuration with state not in $H$ and both successors in $\mathcal A$ is in $\mathcal A$.

\paragraph{Configuration game $CG(M,C)$.} At an $\exists$ configuration $C$, Red picks $i$ and $D:=\Succ_i(C)$, a $\forall$ configuration. If the state of $D$ is in $H$, Red wins; otherwise Blue picks $i'$ and play continues from $\Succ_{i'}(D)$. An infinite play is a Blue win. (A1)--(A3) are the attractor rules of this game, so Red wins $CG(M,C)$ if and only if $C\in\Acc(M)$.

\begin{lemma}[normal form]\label{lem:nf}
For every $\Pi\in\EXPTIME$ there are an NF machine $M$, a polynomial $s(n)$ and a polynomial-time map $w\mapsto C_0(w)$, an $\exists$ configuration of $M$ on $s(|w|)$ cells, such that $w\in\Pi$ if and only if $C_0(w)\in\Acc(M)$.
\end{lemma}

\begin{proof}
(i) By Cor.~3.6 of \cite{cks81}, $\Pi=L(M_0)$ for an alternating machine $M_0$ accepting in space $n^c$ with $c\ge1$ (so $S(n)=n^c\ge\log n$), which is constructible in space $n^c$. Thm.~2.6(b) gives $N_0$ with $L(N_0)=\Pi$, all paths from the initial configuration finite and of bounded length, and reachable configurations of space at most $|w|^c$. If $N_0$ has negating states, apply Thm.~2.5; its construction keeps the successor relation, hence path lengths and space. Because every path from the initial configuration is finite, $l^*$ on the reachable configurations takes values in $\{0,1\}$ and satisfies the Boolean recursion: the value of a configuration is the disjunction ($\exists$) or conjunction ($\forall$) of its successors' values, $1$ at accepting and $0$ at rejecting configurations. (Induction on the height $h$ of a configuration, the length of its longest path: $\tau^{h+1}$ of the everywhere-$\bot$ labelling gives it a value in $\{0,1\}$, and $\tau$ does not change it afterwards.)

(ii) \emph{One tape} (standard). Simulate $N_0$ by the standard one-tape machine $N_1$: the input and the $k$ work tapes are kept on tracks between $\vdash$ and $\dashv$, with the heads marked, on $s(n)=O(n+n^c)$ cells. One step of $N_0$ from a configuration becomes a deterministic sweep collecting the scanned symbols, a branching that picks one of the finitely many transitions allowed for them, and a deterministic sweep applying it. The branching is made binary by a fixed binary tree of fresh states of the type of the current state, and every deterministic step is given two equal choices (stay moves allowed). A configuration whose two successors are equal has the value of that successor whatever its type, and a binary tree of disjunction (conjunction) nodes computes the disjunction (conjunction) of its leaves; all paths stay finite. So the value of $C_0(w)$ in $N_1$ equals the value of the initial configuration in $N_0$. The simulation itself is the textbook multitape-to-one-tape construction (for the deterministic form see \cite[Thm.~7.2]{hu79}), and we do not write it out. Alternation survives because each step of $N_0$ becomes a gadget whose value is the disjunction or conjunction of its branch values, the deterministic nodes having two equal children. The $s(n)$ cells hold the input track with its endmarkers and $S(n)+1$ cells per work track (a work head can stand one cell past the nonblank contents, and every head moves at each step).

(iii) \emph{Accept and reject.} Make the accepting states the halting set $H$, of type $\forall$. Make each rejecting state $r$ an $\exists$ state whose two transitions, on every symbol, stay in place and enter a fresh $\forall$ state $\bar r$ whose two transitions stay and return to $r$ (a $2$-cycle). (iv) \emph{Alternation.} Route every transition between two states of the same type (accepting counted as $\forall$, rejecting as $\exists$) through a fresh dummy state of the other type whose two transitions stay and enter the target. If the start state is $\forall$, add a fresh $\exists$ start state whose transitions stay and enter it. Let $M$ be the result.

\emph{Correctness of (iii)--(iv).} Let $M^-$ be $M$ with the rejecting states kept as rejecting states (no $2$-cycle). The dummies of (iv) have one successor, so as in (ii) they do not change values, and every path of $M^-$ from $C_0(w)$ is finite. Claim: every configuration $C$ reachable in $M^-$ has $C\in\Acc(M)$ if and only if its value in $M^-$ is $1$. Induction on the height of $C$. Height $0$: $C$ is accepting, so its state is in $H$ and $C\in\Acc(M)$; or $C$ is rejecting, so it lies in the set $R$ of $2$-cycle configurations; $R\cap\Acc(M)=\emptyset$, because $\Acc(M)\setminus R$ still satisfies (A1)--(A3) (no state of $R$ is halting, and every successor of a configuration of $R$ is in $R$), so leastness excludes $R$. Height $>0$: $C$ is $\exists$, or $\forall$ with state not in $H$, with the same successors in $M$ and $M^-$; $\Acc(M)$ is a fixed point of (A1)--(A3), so $C\in\Acc(M)$ if and only if some ($\exists$) or both ($\forall$) successors are in $\Acc(M)$, and the induction hypothesis turns this into the recursion for the value.
\end{proof}

\begin{remark}[Chung's form]\label{rem:chungform}
Chung states the base \cite[p.~30, footnote~1]{chu26} for linear-bounded alternating machines, deciding rejection, with Player~I making the existential choices and a universal start with one successor; no citation is given. Linear space follows by padding: for $M$ with space $s(n)$, $\{w\#^{s(|w|)}:w\in\Pi\}$ is accepted in linear space, and $w\mapsto w\#^{s(|w|)}$ is a polynomial-time reduction. We do not need it, because our reduction takes $s(|w|)$ as a parameter. Chung's form is the dual of ours (swap $\exists$ and $\forall$, accept and reject); after Thm.~2.6(b) of \cite{cks81} all paths are finite, so acceptance and rejection are complementary and both forms are hard. We use the form that matches acceptance in \cite{cks81} and puts the reachability objective on Red.
\end{remark}

\subsection{From the machine to the latch game}\label{app:latch}

This step follows Chung's Theorem~20 \cite[pp.~29--30]{chu26}.

\paragraph{Encoding.} Let $\Delta:=\Gamma\cup(Q\times\Gamma)$, with $\Gamma$ the tape alphabet. A configuration $(q,h,\beta_1\cdots\beta_s)$ (state $q$, head on cell $h$) is the word $c_1\cdots c_s$ with $c_h=(q,\beta_h)$, the \emph{head symbol}, and $c_j=\beta_j$ otherwise. Fix an injective code $\Delta\to\{0,1\}^k$, $k=\lceil\log_2|\Delta|\rceil$; then $\enc(C)\in\{0,1\}^{ks}$, and $U_j$ denotes the $j$-th block of $k$ bits of $U\in\{0,1\}^{ks}$. $[U_j=\gamma]$ is the conjunction of the $k$ literals saying that block $j$ codes $\gamma$.

\paragraph{Local rule.} For $\gamma_1,\gamma_3\in\Delta\cup\{\square\}$ ($\square$ = outside the tape) and $\gamma_2\in\Delta$, with at most one head symbol among $\gamma_1,\gamma_2,\gamma_3$ and $\gamma_2$ not a head symbol with state in $H$, let $f_i(\gamma_1,\gamma_2,\gamma_3)$ be: $(q',\beta')$ if $\gamma_2=(q,\beta)$ and $\delta_i(q,\beta)=(q',\beta',0)$; $\beta'$ if $\gamma_2=(q,\beta)$ and $\delta_i(q,\beta)=(q',\beta',\pm1)$; $(q',\gamma_2)$ if $\gamma_1=(q,\beta)$ with $q\notin H$ and $\delta_i(q,\beta)=(q',\cdot,+1)$, or $\gamma_3=(q,\beta)$ with $q\notin H$ and $\delta_i(q,\beta)=(q',\cdot,-1)$; and $\gamma_2$ otherwise.

\paragraph{Window formula.} With a choice-bit variable $\iota$ and $U,V\in\{0,1\}^{ks}$,
\begin{multline*}
\Nbar(\iota,U,V):=\bigvee_{\substack{j\le s,\ q\in H\\ \beta\in\Gamma}}[U_j=(q,\beta)]\\
\vee\ \bigvee_{j\le s}\ \bigvee_{(\gamma_1,\gamma_2,\gamma_3)}\ \bigvee_{i\in\{0,1\}}\ \bigvee_{\substack{\pi\in\{0,1\}^k\\ \pi\neq\mathrm{code}\,f_i(\gamma_1,\gamma_2,\gamma_3)}}\bigl([\iota=i]\wedge[U_{j-1}=\gamma_1]\\
\wedge[U_j=\gamma_2]\wedge[U_{j+1}=\gamma_3]\wedge[V_j=\pi]\bigr),
\end{multline*}
where $(\gamma_1,\gamma_2,\gamma_3)$ runs over the triples on which $f_i$ is defined, with $\gamma_1=\square$ exactly when $j=1$ and $\gamma_3=\square$ exactly when $j=s$ (a $\square$ contributes no literal), and $\pi$ runs over all $k$-bit patterns. It has at most $s\,(2(|\Delta|+1)^3\cdot2^k+|H||\Gamma|)$ terms of width at most $4k+1$, which is $O(s)$ for a fixed machine, and no term repeats a variable (the blocks, $V_j$ and $\iota$ are disjoint).

\begin{lemma}[window formula]\label{lem:window}
Let $C$ be an NF configuration (exactly one head symbol, $\vdash$ in cell $1$ and $\dashv$ in cell $s$) and $U=\enc(C)$. For every $V\in\{0,1\}^{ks}$ and $i$: $\Nbar(i,U,V)=1$ if and only if the state of $C$ is in $H$ or $V\neq\enc(\Succ_i(C))$.
\end{lemma}

\begin{proof}
If the state of $C$ is in $H$, a halting term is true. Otherwise no halting term is true, and a window term can be true only with $(\gamma_1,\gamma_2,\gamma_3)$ the actual blocks $(U_{j-1},U_j,U_{j+1})$ of $U$. Let the head be at $h$ with $\delta_i(q,\beta_h)=(q',\beta',d)$. Then $\enc(\Succ_i(C))_j=f_i(U_{j-1},U_j,U_{j+1})$ for every $j$: at $j=h$ the second clause gives $(q',\beta')$ or $\beta'$; at $j=h+d$ ($d\neq0$; $1\le h+d\le s$ by the endmarkers) the third clause gives $(q',\beta_j)$; at every other $j$ the window holds no head, or a head whose move does not reach $j$, and $f_i$ returns $U_j$. So the true window terms are those with $\pi=V_j\neq\mathrm{code}(\enc(\Succ_iC)_j)$, and one exists if and only if $V\neq\enc(\Succ_iC)$.
\end{proof}

\paragraph{The latch instance.} Let $n:=2ks+1$. Blue's vector is $x=(U^1,U^2,b)$ with $U^1,U^2\in\{0,1\}^{ks}$ and one bit $b$, so $\tilde x=(\tilde U^1,\tilde U^2,\tilde b)$; Red's bit is $y$. Let
\[
\varphi_1:=\Nbar(y,\tilde U^1,U^2)\vee\Nbar(b,U^2,U^1),\qquad x^0:=(\enc C_0(w),0^{ks},0),\qquad\text{Red first}.
\]
This is Chung's $\varphi_1$ \cite[p.~30]{chu26}, a disjunction of two negated successor checks, without his auxiliary variables (width is free here), with the window formula in place of his successor formula, and with the roles dual to his: Red, Player~II, makes the existential choices.

\begin{lemma}[latch game]\label{lem:latch}
Red wins the latch game $(n,\varphi_1,x^0)$ if and only if $C_0(w)\in\Acc(M)$, that is, if and only if $w\in\Pi$.
\end{lemma}

\begin{proof}
Invariant: at each Red turn $U^1=\enc(C)$ for an $\exists$ configuration $C$; it holds at the start. Red sets $y$. Blue copies, so $\tilde U^1=\enc(C)$, and picks $x'=(U^{1\prime},U^{2\prime},b')$. $C$ is $\exists$, hence not halting, so by Lemma~\ref{lem:window} $\Nbar(y,\tilde U^1,U^{2\prime})=0$ if and only if $U^{2\prime}=\enc(D)$ with $D:=\Succ_y(C)$, a $\forall$ configuration. Given that, Lemma~\ref{lem:window} again gives $\Nbar(b',U^{2\prime},U^{1\prime})=0$ if and only if the state of $D$ is not in $H$ and $U^{1\prime}=\enc(\Succ_{b'}(D))$. So Blue survives the turn if and only if $D$ is not halting, and then exactly by $x'=(\enc\Succ_{b'}(D),\enc D,b')$ for a bit $b'$ of its choice; the invariant holds with $C'=\Succ_{b'}(D)$. The latch game from $x^0$ is therefore $CG(M,C_0(w))$ round by round, with the same terminal condition, and an infinite play is a Blue win in both. Conclude with Section~\ref{app:base} and Lemma~\ref{lem:nf}.
\end{proof}

\subsection{From the latch game to single flips}\label{app:list}

\paragraph{Credit and change.} The sequencing is Chung's list from the proof of his Theorem~16 \cite[pp.~27--28, Fig.~4.1]{chu26}: entries of alternating ownership, each player obliged to make its entry equal to its predecessor, a twist at the wrap-around, and XOR pairs that let a player choose a value. The boundary-guarded checks are those of his Theorem~21 \cite[p.~32]{chu26}. His Theorem~21 instead gives every list entry to Player~I and drives the boundary with clocks $c_1,c_2$ (Player~II) and $d$ (Player~I) and a protocol for Player~II's choice, so that Player~II's formula is a constant. We do not need that constancy, so Red owns every second entry, as in his Theorem~16. Red's choice $y$ is then itself a list entry, and no clocks or choice protocol are needed. The price is a Red formula $\phi_R$ of size $O(n)$, which the escape gadget of Section~\ref{app:escape} accepts.

\paragraph{Variables and list.} Blue owns $a$ and $\tilde x_i,\tilde x'_i,x_i,x'_i$ ($1\le i\le n$); Red owns $y,y'$ and $t_i,u_i$ ($1\le i\le n$). The list $(\ell_1,\dots,\ell_N)$, $N=4n+2$, has Blue's entries at odd positions and Red's at even positions:
\[
(\ell_1,\dots,\ell_N)=(a,\,Y,\,\tilde X_1,t_1,\tilde X_2,t_2,\dots,\tilde X_n,t_n,\,X_1,u_1,\dots,X_n,u_n),
\]
with $Y:=y\oplus y'$, $\tilde X_i:=\tilde x_i\oplus\tilde x'_i$ and $X_i:=x_i\oplus x'_i$; so $\tilde X_i=\ell_{2i+1}$, $t_i=\ell_{2i+2}$, $X_i=\ell_{2n+2i+1}$, $u_i=\ell_{2n+2i+2}$ and $\ell_N=u_n$. Flipping either variable of an XOR entry toggles the entry.

\paragraph{Formulas.}
\begin{itemize}[nosep]
\item[(B0)] $\ell_1=\ell_N$, that is $a=u_n$.
\item[(B1)] $\ell_i\neq\ell_{i-1}$ for odd $i$, $3\le i\le N-1$.
\item[(B2)] $\tilde X_i\neq t_i\ \wedge\ \tilde x_i\neq x_i$, for $1\le i\le n$.
\item[(B3)] $X_n\neq u_n\ \wedge\ \varphi_1(x,\tilde x,y)$.
\end{itemize}
Let $\phi_B:=B0\vee B1\vee B2\vee B3$ and $\phi_R:=\bigvee_{j\text{ even},\,2\le j\le N}P_j$ with $P_j:=(\ell_j\neq\ell_{j-1})$. As DNFs: a parity condition is the disjunction of its minterms; $B0$ has $2$ terms; $B1$ has $8+4(2n-1)=8n+4$ (the pair $(\tilde X_1,Y)$ has $4$ variables, the other pairs $3$); $B2_i$ has $4$ minterms over $\tilde x_i,\tilde x'_i,t_i,x_i$; $B3$ is $\bigvee(\mu\wedge T)$ over the $4$ minterms $\mu$ of $x_n\oplus x'_n\oplus u_n=1$ and the terms $T$ of $\varphi_1$, where $\mu\wedge T$ merges a repeated literal and is deleted when it is contradictory ($T$ may contain $x_n=b$). Each $P_j$ and each $\neg P_j$ has $4$ minterms over $3$ variables.

\paragraph{Starts.} $\alpha_B$: every list entry is $0$ ($a=y=y'=\tilde x=\tilde x'=t=u=0$, and $x=x'=x^0$). $\alpha_R$: $\alpha_B$ with $a=1$.

\paragraph{Phases.} For $0\le k\le N$ and $v\in\{0,1\}$, an assignment is \emph{in phase $P(k,v)$} if $\ell_j=v$ for $j\le k$ and $\ell_j=1-v$ for $j>k$ (other variables arbitrary). $P(0,v)=P(N,1-v)$; $\alpha_B$ is in $P(0,1)$ and $\alpha_R$ in $P(1,1)$. \emph{Boundary fact:} in $P(k,v)$ with $1\le k\le N-1$ the only $j\in[2,N]$ with $\ell_j\neq\ell_{j-1}$ is $j=k+1$, and $\ell_1=v\neq\ell_N$; in $P(0,v)$ there is no such $j$, and $\ell_1=\ell_N$.

\begin{lemma}[forcing]\label{lem:forcing}
Let $0\le k\le N$ and $v\in\{0,1\}$.
\begin{enumerate}[label=(\alph*),nosep]
\item In $P(k,v)$: $B0\vee B1$ is true if and only if $k$ is even; $\phi_R$ is true if and only if $k$ is odd; the guard $\tilde X_i\neq t_i$ is true if and only if $k=2i+1$; the guard $X_n\neq u_n$ is true if and only if $k=N-1$.
\item If $k$ is even and Blue is to move, a Blue move of $G$ (a flip of any Blue variable, or a pass) leaves $B0\vee B1$ false if and only if it flips a variable of $\ell_{k+1}$; the result is in $P(k+1,v)$.
\item If $k$ is odd and Red is to move, a Red move leaves $\phi_R$ false if and only if it flips a variable of $\ell_{k+1}$; the result is in $P(k+1,v)$.
\item After a Blue move into $P(k+1,v)$ ($k$ even): if $k+1=2i+1$, $B2$ is false if and only if $\tilde x_i=x_i$, which holds after exactly one of the two flips of $\tilde X_i$; if $k+1=N-1$, $B3$ is false if and only if $\varphi_1(x,\tilde x,y)=0$; otherwise $B2\vee B3$ is false.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $B1$ consists of the pairs $j$ odd, $j\ge3$, and $\phi_R$ of the pairs $j$ even, $j\ge2$; by the boundary fact the only true pair is $j=k+1$, which is odd if and only if $k$ is even; for $k=0$ ($=N$) no pair is true but $B0$ is; for $1\le k\le N-1$, $B0$ is false. The guards are the pairs $j=2i+2$ and $j=N$, true if and only if $k+1=j$. (b) $k=0$: $B0=(a=u_n)$ is true and its only Blue variable is $a=\ell_1$. $2\le k\le N-2$: the $B1$ pair $j=k+1$ is true and its variables are those of $\ell_{k+1}$ (Blue's) and $\ell_k$ (Red's). So any other Blue move, a pass included, keeps a true term true. Flipping a variable of $\ell_{k+1}$ moves the boundary to $P(k+1,v)$, $k+1$ odd, where $B0\vee B1$ is false by (a). (c) The $\phi_R$ pair $j=k+1$ is true and involves $\ell_{k+1}$ (Red's) and $\ell_k$ (Blue's); as in (b). (d) By (a) only the named guard is true after the move. The flip of $\tilde X_i$ does not change $x_i$; flipping $\tilde x_i$ toggles $\tilde x_i$ and flipping $\tilde x'_i$ keeps it, so exactly one of them gives $\tilde x_i=x_i$.
\end{proof}

So in every phase exactly the mover carries an obligation, and only the next list entry discharges it.

\begin{lemma}[one sweep is one latch round]\label{lem:sweep}
Let $\alpha$ be in $P(1,v)$, Red to move, and $\xi:=x(\alpha)$. Red wins $G(\phi_B,\phi_R)$ from $(\alpha,\mathrm{Red})$ if and only if Red wins the latch game from $(\xi,\text{Red to move})$. Moreover $\phi_R(\alpha_B)$ and $\phi_B(\alpha_R)$ are false, and from $(\alpha_B,\mathrm{Blue})$ Blue's only move that does not lose $G$ at once is flipping $a$, which reaches $(\alpha_R,\mathrm{Red})$. So $G$ from $\alpha_B$ (Blue first), $G$ from $\alpha_R$ (Red first) and the latch game from $x^0$ have the same winner.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:forcing}(b)--(c), every move other than ``flip a variable of the next entry'' loses $G$ at once for the mover (Blue: $B0\vee B1$ is true after its move; Red: $\phi_R$ is true after its move). So a $G$-play that has not ended runs through $P(1,v),P(2,v),\dots,P(N,v)=P(0,1-v),P(1,1-v),\dots$ with strictly alternating movers. The only freedom in a sweep is: Red's flip of $y$ or $y'$ at the entry $Y$, which sets $y$ to either value; Blue's flip at $\tilde X_i$, forced by Lemma~\ref{lem:forcing}(d) to give $\tilde x_i=x_i$, where $x_i$ still has its value from the start of the sweep ($X_i$ comes later); Blue's flips at $X_1,\dots,X_n$, which set $x$ to any vector; and the test $B3$ right after the flip of $X_n$, which Blue fails if and only if $\varphi_1(x_{\mathrm{new}},\tilde x=x_{\mathrm{old}},y)=1$. The moves at $a$, $t_i$ and $u_i$ are unique, and by Lemma~\ref{lem:forcing}(d) no other $B2$ or $B3$ term is true after any Blue move of the sweep. So one sweep is one latch round: Red sets $y$, Blue copies $\tilde x:=x$ and sets $x$, and Blue loses if and only if $\varphi_1$ is true. Strategies transfer round by round in both directions; an infinite $G$-play corresponds to an infinite latch play, a Blue win in both. The statements about $\alpha_B$ and $\alpha_R$ are Lemma~\ref{lem:forcing}(a)--(b) with $k=0$ and $k=1$.
\end{proof}

\paragraph{Passes and stalling.} Blue's pass loses in every phase in which Blue is to move (Lemma~\ref{lem:forcing}(b)). Red's pass leaves $\phi_R$ true and so loses $G$ (in $\Lz(\phi)$ it hands Blue the escape of Section~\ref{app:escape}). Red gains nothing by stalling: Blue then has no obligation, and an infinite play is Blue's.

\subsection{From single flips to the lazy game: the escape gadget}\label{app:escape}

This step is Chung's Theorem~22 \cite[pp.~33--34]{chu26}. Add fresh Blue variables $e_j$, one for each even $j\in[2,N]$ (one per part $P_j$ of $\phi_R$), and $z$, and let
\[
\phi:=\Bigl((\phi_B\vee z)\wedge\bigwedge_j\neg e_j\Bigr)\vee\bigvee_j\bigl(e_j\wedge\neg z\wedge\neg P_j\bigr).
\]
This is Chung's formula \cite[p.~33]{chu26} with Player~II's formula partitioned into the parts $P_j$. As a DNF: the \emph{first group} consists of $T\wedge\bigwedge_j\neg e_j$ for each term $T$ of $\phi_B$, and $z\wedge\bigwedge_j\neg e_j$; the \emph{second group} of $e_j\wedge\neg z\wedge\mu$ for the $4$ minterms $\mu$ of $\neg P_j$.

\begin{lemma}[escape]\label{lem:escape}
Let $\phi_B$ and $\phi_R=\bigvee_jP_j$ be any DNFs over $X\cup Y$ in which no $e_j$ and no $z$ occurs, and $\phi$ as above. Let $\alpha$ have $e=z=0$.
\begin{enumerate}[label=(\roman*),nosep]
\item If $\phi_R(\alpha)$ is false, Red wins $\Lz(\phi)$ from $(\alpha,\mathrm{Blue})$ if and only if Red wins $G(\phi_B,\phi_R)$ from $(\alpha,\mathrm{Blue})$.
\item If $\phi_B(\alpha)$ is false, Red wins $\Lz(\phi)$ from $(\alpha,\mathrm{Red})$ if and only if Red wins $G$ from $(\alpha,\mathrm{Red})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(E1) If $e=z=0$, then $\phi=\phi_B$. (E2) Blue to move, $e=z=0$, $\phi_R(\alpha)$ false: flipping $z$ makes the term $z\wedge\bigwedge\neg e_j$ true; flipping $e_j$ makes $e_j\wedge\neg z\wedge\neg P_j$ true, since $P_j(\alpha)$ is false and the flip does not change it. So both lose at once, and every other Blue move leads to some $\alpha'$ with $e=z=0$ and $\phi(\alpha')=\phi_B(\alpha')$. (E3) Blue to move, $e=z=0$, $P_j(\alpha)$ true for some $j$: Blue wins. Blue flips $e_j$: the first group is false ($e_j=1$), $e_j\wedge\neg z\wedge\neg P_j$ is false ($P_j$ unchanged), and the other $e$'s are $0$, so $\phi$ is false. At its next turn Blue flips $z$: the first group is false ($e_j=1$) and the second is false ($z=1$). Afterwards Blue passes; Red cannot change $e_j$ or $z$, so $\phi$ is false at every later Red turn.

($\Leftarrow$) Let $\sigma$ win $G$ for Red; Red follows $\sigma$ in $\Lz(\phi)$. By induction every Blue turn has $e=z=0$ and $\phi_R$ false ($\sigma$ never makes $\phi_R$ true, which would lose $G$; at the start by the hypothesis of (i), and in case (ii) Red moves first). By (E2) each Blue move either loses at once or is a $G$-move after which $\phi=\phi_B$, so the $\Lz$-play is a $G$-play consistent with $\sigma$ until $\phi_B$ is true after a Blue move, which $\sigma$ forces within finitely many moves; $\phi$ is then true at the start of Red's turn. In case (ii), $\phi(\alpha)=\phi_B(\alpha)$ is false, so the start is not already a Red win in $\Lz(\phi)$ either.

($\Rightarrow$) If Red does not win $G$, Blue has a strategy $\beta$ in $G$ that never loses (Section~\ref{app:games}). In $\Lz(\phi)$ Blue follows $\beta$ while $\phi_R$ is false at its turns, and switches to (E3) at the first Blue turn with $\phi_R$ true (Red's previous move would have lost $G$). Before the switch the positions are $G$-positions with $e=z=0$, and $\phi=\phi_B$ is false after every Blue move, so no Red turn starts with $\phi$ true; after it, (E3) applies.
\end{proof}

$\phi_R$ contains Blue's list variables; the proof never needs otherwise (Chung's Player~II formula likewise contains a variable of Player~I). The literal $\neg z$ is needed in general: without it, Red could falsify $P_j$ after the escape.

\subsection{Proof of Theorem~\ref{thm:sfl}}\label{app:proofS}

\begin{proof}[Proof of Theorem~\ref{thm:sfl}]
Given $w$, compute $s=s(|w|)$, $C_0(w)$, $\varphi_1$ and $x^0$ (Section~\ref{app:latch}), the list formulas (Section~\ref{app:list}) and $\phi$ (Section~\ref{app:escape}), and set $\phi_w:=\phi$, $\alpha_w:=\alpha_B$ and $\alpha'_w:=\alpha_R$ (both with $e=z=0$). By Lemma~\ref{lem:escape}(i) ($\phi_R(\alpha_B)$ is false), Lemma~\ref{lem:sweep} and Lemma~\ref{lem:latch}: Red wins $\Lz(\phi)$ from $(\alpha_B,\mathrm{Blue})$ $\iff$ Red wins $G$ from $(\alpha_B,\mathrm{Blue})$ $\iff$ Red wins the latch game from $x^0$ $\iff$ $w\in\Pi$. $\phi(\alpha_B)=\phi_B(\alpha_B)$ is true (by $B0$). From $(\alpha_B,\mathrm{Blue})$, (E2) and Lemma~\ref{lem:forcing}(b) show that flipping $a$ is the only move after which $\phi$ is false; it reaches $\alpha_R$, where $\phi(\alpha_R)=\phi_B(\alpha_R)$ is false (Lemma~\ref{lem:forcing}(a)). Lemma~\ref{lem:escape}(ii) with Lemma~\ref{lem:sweep} gives the Red-first statement directly.

\emph{Terms.} No term repeats a variable: the window terms read disjoint blocks, the parity minterms read distinct variables, and the only overlap, $x_n=b$ inside $B3$, is merged or deleted. No term is empty or contradictory, and every term contains a negated escape literal ($\neg e_j$ or $\neg z$), so $\phi$ is not identically true.

\emph{Size.} $n=2ks+1$. Terms: $|\phi|\le(|\phi_B|+1)+4(2n+1)\le20n+11+4|\varphi_1|$, with $|\varphi_1|=2|\Nbar|=O(s)$. Variables: Blue $6n+3$ ($a$, $\tilde x$, $\tilde x'$, $x$, $x'$, the $2n+1$ escape variables $e_j$, and $z$), Red $2n+2$. Width: at most $4k+4+(2n+1)$ in the first group and $5$ in the second. All of it is computable in time polynomial in $|w|$.

\emph{Membership and the equivalent form.} Retrograde analysis over the $2^{|X|+|Y|+1}$ positions of $\Lz(\phi)$ decides the winner in exponential time (cf.\ \cite[Lemma~2, p.~19]{chu26}). By Section~\ref{sec:lazy}, Player~I wins Single-formula Flip-Zero-Or-One Lose on $(\phi_w,\alpha_w,\text{Player~I first})$ if and only if $w\notin\Pi$; $\EXPTIME$ is closed under complement, so that game with Player~I first is $\EXPTIME$-complete.
\end{proof}

\subsection{Chung's Theorems~20--22 and what changed}\label{app:chung}

\emph{Theorem~20} \cite[pp.~29--30]{chu26} is kept as Lemma~\ref{lem:latch}, with the first mover and the initial values fixed (Red first, $U^1=\enc C_0$), the normal form derived from \cite{cks81} with a proof (Lemma~\ref{lem:nf}) instead of asserted without citation, the roles dualized, and the successor formula replaced by the window formula. \emph{Theorem~21} \cite[pp.~30--33]{chu26}: as printed, the initial values (every variable $0$ except the clocks $c_1,c_2,d$, which start at $1$; p.~31) and the convention that Player~II moves first (p.~33) give a start position from which Player~II wins every instance of the reduction within four plies, because Player~I's first turn is needed both to start the list and to advance the clock $d$. Letting Player~I move first, starting the clocks at $0$, or starting the list variable $m_1$ at $1$ each restores the intended values on small instances (Appendix~\ref{app:checks}). We do not use the clock construction; Section~\ref{app:list} replaces it, and our starts are rest positions of the protocol: $\alpha_B$ at a Blue obligation ($k=0$) with Blue to move, and $\alpha_R$ at a Red obligation ($k=1$) with Red to move. The analogue of the printed start is $\alpha_B$ with Red to move, an immediate Red win. \emph{Theorem~22} \cite[pp.~33--34]{chu26} is kept as Lemma~\ref{lem:escape}, proved for arbitrary $\phi_B$ and $\phi_R$; its width bound is not needed.

\section{Computer checks}\label{app:checks}

The proofs above do not depend on computation. The checks below are supporting evidence only; all are exhaustive solves or exhaustive enumerations on small instances, run as single processes. We say what each covered.

\paragraph{Toolkit and Reduction Lemma.} A program implementing the rules of GMG-L restricted to slides (listed lines, every legal removal choice, retrograde analysis), with the punisher modelled by ``a Red mill ends the search as a Red success'', that is, Lemma~\ref{lem:T3} assumed rather than searched. For every start position it compared the value of $\TG$ with three board values: \emph{noesc} (Red never escapes; a lower bound on the board value), \emph{strict} (Blue answers every escape with the pin answer; an upper bound) and \emph{rb} (Blue free except that gadget stones move only as pin answers; a tighter upper bound). On $40$ random connected arenas with $4$ to $6$ vertices, $1$ or $2$ targets and $1$ or $2$ tokens of each colour (all $1536$ start positions, both players to move), and on $150$ further arenas ($6004$ start positions), $\TG$, noesc, strict and rb agreed everywhere; the unrestricted board search finished on $17$ of the first $40$ arenas and agreed. Throughout, the program asserted Lemma~\ref{lem:T2} and Lemma~\ref{lem:T4}(a)--(e) at every position searched. For the chain of Theorem~\ref{thm:listed}, on every graph with at most $4$ labelled vertices, every non-empty guard set $D$ and every $i_0$ ($2153$ rows, $767$ Attacker wins), eternal domination, $\TG$ on $P(G,D)$ and noesc agreed; strict agreed as well on graphs with at most $3$ vertices ($105$ rows) and rb on graphs with at most $3$ vertices. As a negative control, the boards without pockets matched $\TG$ without passes, which differs from $\TG$ with passes on $404$ of $1536$ positions. An earlier version of the pin gadget, with the target in the middle of its line, failed this check in the double-escape case described after Lemma~\ref{lem:T4}. Not covered: Lemma~\ref{lem:T1}, Lemma~\ref{lem:T3}, boards with more than two targets in the rb and unrestricted searches, and GMG drawings.

\paragraph{Red tokens on targets.} The same program on start positions with at least one Red token on a target: $190$ random arenas, $5300$ start positions, $2360$ of them Red wins; $\TGp$, noesc, strict and rb agreed everywhere.

\paragraph{Crossover and merge.} The crossover with each of its four outer homes attached to one of three kinds of stub ($81$ configurations, both movers; $162$ games, $822{,}144$ positions) and the merge ($27$ configurations, $54$ games, $11{,}708$ positions), solved exactly: no mismatch with Lemmas~\ref{lem:crossover} and~\ref{lem:merge}, including the unique replies of Lemma~\ref{lem:crossover}(b), the two parries of Lemma~\ref{lem:crossover}(c), and no legal move other than a pass at rest in the $16$ configurations without a launcher.

\paragraph{The Evaluator Lemma.} (1) Exact solves of $\TGp$ on $E(\phi)$ against $\Lz(\phi)$, on every assignment and both movers: $8$ fixed and $110$ random formulas, no mismatch; five negative controls, one for each part of Remark~\ref{rem:parts}, each with mismatches. This check found the exploit that led to the private last home. (2) Blue's strategy $\sigma_B$ played against every Red move: $23$ named arenas (merge chains and trees, crossovers next to merges and terminals, double crossings) and $5169$ random arenas with up to $340$ vertices; $265{,}912$ starts from which Red does not win $\Lz(\phi)$, $25.9$ million positions at Red's turn, no Red win. On the Red side, $106{,}632$ Red-win starts were certified. Three controls failed as they should. (3) An exact solver on $19$ arenas with up to $1.4$ million positions: $208$ rest positions, no mismatch with $\Lz(\phi)$. (4) A recognizer for regular and good positions: all $5{,}842{,}004$ positions reached by $\sigma_B$ in $1655$ runs (arenas with up to $482$ vertices, corked copies included) are regular and good; (D1)--(D3) hold; and each of the $28{,}713{,}805$ Red moves falls in one case of the proof of Lemma~\ref{lem:invariant} and is answered as the proof says. Enumerating all regular positions of $119$ arenas ($1{,}069{,}400$ positions) showed that without condition (A) the lemma fails on $28{,}842$ pairs of a position and a move, and that with (A) it holds from all $947{,}838$ good positions; this is how condition (A) was found. (5) Lemma~\ref{lem:corked} on $9$ instances with $76$ start assignments ($31$ Red wins, $45$ not), no failure. (6) A second program, written from the text, builds $E(\phi)$ from Table~\ref{tab:neighbours} (bubble-sort crossovers, chained merges, no plain steps) and plays $\sigma_B$ against every Red move, branching over every choice $\sigma_B$ leaves open (every admissible formula move, every arena-false contest guard at a launch, every parry of the preferred class): $63$ formulas ($3$ fixed, one with a Blue literal of three occurrences; $60$ random with at most $2$ variables per player, $4$ terms and width $3$), $277$ starts, $401{,}488$ positions, no failure. Launching with the guard of an arena-true literal instead fails on all $8$ starts of the fixed formulas. These checks test ($\Rightarrow$) of Lemma~\ref{lem:evaluator} and the strategy; Lemma~\ref{lem:reduction} was not run on the boards of $E(\phi)$, which are too large for the Morris program.

\paragraph{Layout and drawings.} A program placed every vertex and routed every polyline of $D(\phi)$ exactly as in Table~\ref{tab:coords}, and tested in exact integer arithmetic (coordinates times $6$) for crossings, overlaps, vertices on non-incident edges and coinciding vertices; it also asserted the vertex count of Lemma~\ref{lem:layout}, the bound on $C$, and that no two wires of one term or one literal cross and no two wires cross twice. On $704$ random formulas (up to $10$ terms of up to $7$ literals, up to $4$ variables per player, including variables that occur nowhere, single-literal groups and both literals of a Blue variable), with up to $7274$ vertices and $503$ crossovers, it found no violation; moving one interlock produced $3$ crossings, and moving a pocket edge below the arena $155$ violations. A second program drew $180$ random integer planar drawings (grid graphs, which have many collinear paths of length two, and random straight-line graphs), attached pin gadgets as in Lemma~\ref{lem:discs}, and perturbed them as in Lemma~\ref{lem:T1} with a generic $\delta$: a planar $\varepsilon=2^{-m}$ ($m\le33$) whose collinear paths of length two are exactly the designated triples was found every time, removing $1182$ accidental collinear paths in all. A third program confirmed the counterexample of Remark~\ref{rem:buffer}: under protect, with $8$, $12$ or $20$ buffer stones, Red does not force a win ($472$, $504$ and $568$ positions).

\paragraph{Theorem~\ref{thm:sfl}.} Exact solves of every stage of the reduction, with the formulas built as explicit DNFs. Latch formulas with $n=1$ ($4$ formulas, $2$ start values): the latch game, $G$ from $\alpha_B$ and from $\alpha_R$, and $\Lz(\phi)$ from $\alpha_B$ (Blue first) and from $\alpha_R$ (Red first) all have the latch value, $\phi(\alpha_B)$ is true and $\phi(\alpha_R)$ false; $\alpha_B$ with Red first is an immediate Red win, as it must be. With $n=2$: $40$ random latch formulas, all values agree. All one-bit configuration graphs ($400$ graphs, $2$ start configurations): the configuration game, the latch game and $G$ from $\alpha_B$ and $\alpha_R$ agree on all $800$, and $\Lz(\phi)$ on every $40$th. The escape gadget on $2000$ random obligation games, of which $976$ satisfy the hypothesis of Lemma~\ref{lem:escape}: $G$ and $\Lz(\phi)$ agree on all $976$; there the parts $P_j$ are single terms, while in the instances they are $3$-variable parities, which the proof covers too. The window formula of $6$ random NF machines ($40{,}336$ terms each) satisfies Lemma~\ref{lem:window} on all $96$ pairs of a configuration and a choice bit per machine. Mutation tests (deleting $B0$, the condition $\tilde x_i\neq x_i$ in $B2$, the literal $\neg z$, or breaking a move of the local rule) produce mismatches. A second program, written from the text, checked Lemma~\ref{lem:forcing}, (E1)--(E3) and the start facts for $n\in\{3,6,11,17\}$ in every phase and for every move: no failure. These checks are small; $\Lz(\phi)$ without shortcuts was solved only at $n=1$. Finally, Chung's printed Theorems~21 and~22 \cite{chu26} at $n=1$ on four latch formulas: with the printed start, Player~II wins all four; with each of the three fixes of Appendix~\ref{app:chung}, the latch values are restored.

\end{document}